\documentclass[a4paper, 12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage{cite}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{assumption}{Assumption (A)}
\newtheorem*{assumptionS}{Assumption (S)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\AG}{\mathrm{Aut}_\Gamma}
\newcommand{\AM}{\mathrm{Aut}_M}
\DeclareMathOperator{\wt}{wt}
\newcommand{\scf}{\mathrm{sc}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\can}{can}
\DeclareMathOperator{\mass}{mass}
\newcommand{\Gol}{\mathcal{G}_{24}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\ob}{\overline{\omega}}
\newcommand{\code}[1]{\texttt{#1}}

\begin{document}
\baselineskip=16.3pt
\parskip=14pt

\title{There does not exist a binary doubly-even self-dual [72,36,16] code with an automorphism of order 3}

\author{Gary McGuire\\ \,\\
School of Mathematics and Statistics\\
University College Dublin\\
Ireland}


\maketitle

\begin{abstract}
Whether a binary doubly-even self-dual $[72,36,16]$ code exists is a long-standing open question. We report an
exhaustive computer search which shows that such a code cannot have an automorphism of order~$3$.

A code with an automorphism
of order~$3$ corresponds to a Hermitian self-dual $[24,12,8]$ code over $\F_4$ and a binary Golay code on the
same $24$ coordinates that satisfy three conditions on supports. We first classify the Hermitian self-dual $[24,12,8]$
codes; up to equivalence under monomial maps and conjugation there are exactly $13,485,816$ such codes.
 They are generated by canonical augmentation from the Hermitian
self-dual $[22,11,\ge 6]$ codes, and completeness is certified by an exact mass identity, which we prove. We then
test each of these codes against all $24!/|M_{24}|$ Golay codes on its coordinates, by a
search that visits every Golay code implicitly and exploits the fact that the octads form a Steiner system. 
The search took $64,000$ CPU hours and found no pair that satisfies the conditions. 
\end{abstract}



\newpage

\section{Introduction}\label{sec:intro}

Whether a binary doubly-even self-dual $[72,36,16]$ code exists is a well-known open question~\cite{Slo73}. A long
series of papers restricts the automorphism group of such a code (see~\cite[Section~6]{Bor15} for the history,
and~\cite{CP82,Bou04,Neb12,FN12,Bor12,BDN13,Bor14,YY14}); as a result it is trivial or isomorphic to $C_2$, $C_3$,
$C_2\times C_2$ or $C_5$~\cite[Theorem~6.3]{Bor15}. This paper treats the case of an automorphism of order~$3$. To
the best of our knowledge it has not been settled in the literature.

Our results are computer-assisted. They depend on two assumptions about our programs, which we tested but did not
prove. Assumption~(A), stated in Section~\ref{sec:complete}, says that three kinds of data computed in a
classification are correct. Assumption~(S), stated in Section~\ref{sec:proofmain}, says that a search program is
correct and that its runs were executed correctly.

\begin{mainthm}\label{thm:main}
Under Assumptions~\textup{(A)} and~\textup{(S)}, no binary doubly-even self-dual $[72,36,16]$ code has an
automorphism of order~$3$.
\end{mainthm}

\begin{maincor}\label{cor:aut}
Under Assumptions~\textup{(A)} and~\textup{(S)}, the automorphism group of a binary doubly-even self-dual
$[72,36,16]$ code is trivial or isomorphic to $C_2$, $C_2\times C_2$ or $C_5$.
\end{maincor}

Corollary~\ref{cor:aut} follows from Theorem~\ref{thm:main} and~\cite[Theorem~6.3]{Bor15}. 

The proof has three parts. The first is known. An automorphism $\sigma$ of order~$3$ has no fixed
points~\cite{Bou04}, and the code decomposes into the subcode fixed by~$\sigma$, which is equivalent to
$\Gol\otimes\langle(1,1,1)\rangle$ with $\Gol$ the extended binary Golay code~\cite[Lemma~3.1]{FN12}, and a
subcode that corresponds to a Hermitian self-dual $[24,12,\ge 8]$ code $E^*$ over $\F_4$~\cite{Huf82,BDN13}. The
minimum weight is~$16$ if and only if three conditions hold, which involve only the supports of the codewords of
$E^*$ of weights $8$, $10$ and $12$ and the octads and dodecads of the Golay code (Theorem~\ref{thm:app}). The
second part is a classification of the codes~$E^*$, which is of independent interest (Theorem~\ref{thm:class}).
The third part is an exhaustive search: each of the $13\,485\,816$ classes is tested against all Golay codes on
its $24$ coordinates (Section~\ref{sec:search}).

\subsection*{Hermitian self-dual codes}
A linear code $C\subseteq\F_4^n$ is \emph{Hermitian self-dual} if $C=C^\perp$ with respect to the Hermitian
inner product $\langle x,y\rangle=\sum_j x_j\bar y_j$, where $\bar a=a^2$. These codes have been studied since
the work of MacWilliams, Odlyzko, Sloane and Ward~\cite{MOSW78}; see~\cite{RS98,Huf05} for surveys. Through the
construction of Calderbank, Rains, Shor and Sloane~\cite{CRSS98} they also give rise to quantum codes, see
e.g.~\cite{DL24,Har24}. The minimum weight of a Hermitian self-dual code of
length~$n$ is at most $2\lfloor n/6\rfloor+2$~\cite{MOSW78}, and codes attaining this bound are called
\emph{extremal}.

The Hermitian self-dual codes have been classified for all lengths up to $14$
in~\cite{MOSW78}, at length $16$ in~\cite{CPS79}, at length $18$ in~\cite{HLMT10} and at length $20$
in~\cite{HM11}. The extremal codes of lengths $18$ and $20$ were enumerated by Huffman~\cite{Huf97}, and the
extremal codes of length $22$ were classified by Harada and Munemasa~\cite{HM11}.
Araya and Harada~\cite[Section~5.1]{AH23} single out length~$24$ as the smallest length $6m$ for which the
classification of the Hermitian self-dual codes of length~$6m$ and minimum weight~$2m$ had not been completed.
At length~$24$ the largest minimum weight is $8=2m$: this is the theorem of Lam and Pless~\cite{LP90} that no
Hermitian self-dual $[24,12,10]$ code exists (see also~\cite[Section~12.3]{RS98}). The only smaller length $6m$
with largest minimum weight $2m$ is $12$ (see~\cite[Table~1]{HM11}), where all codes were classified
in~\cite{MOSW78}.

The weight enumerator of a Hermitian self-dual $[24,12,8]$ code is determined by the number $A_8$ of its
codewords of weight~$8$~\cite{MMS72,MOSW78}; see~\eqref{eq:gleason} below and~\cite[Table~18]{AH23}. Araya and
Harada proved that $A_8=9\beta$ with $1\le\beta\le 253$~\cite[Fact~5.1]{AH23} and listed $27$ values of $\beta$
for which codes were known~\cite[Proposition~5.3]{AH23}; these codes come from~\cite{CP83,Gul00,Kim01,Rus02} and
from two new codes constructed in~\cite{AH23}. According to Roberts~\cite[p.~1]{Rob21}, the $[24,12,8]$ codes
with a nontrivial automorphism of order at least~$3$ were classified by Russeva and Yorgov~\cite{RY98} and by
Russeva~\cite{Rus02}. Further $[24,12,8]$ codes were found by Roberts~\cite{Rob21}, who obtained $347$ such codes
from modifications of circulant constructions, and by Harada~\cite{Har24}, who classified the $[24,12,8]$ codes
among his modified four circulant and modified four $\mu$-circulant codes ($\mu\in\{\omega,\ob\}$); the extended
quadratic residue code of length~$24$ is used in~\cite{DL24}. To the best of our knowledge, no complete
classification at length~$24$ has been published since~\cite{AH23}.

\subsection*{The classification}
Two codes are \emph{weakly equivalent} if one is mapped to the other by a monomial map,
possibly followed by the conjugation $x\mapsto\bar x$ of all coordinates; $\AG(C)$ is the group of all such maps
that fix $C$, and $\AM(C)$ is its subgroup of monomial maps. Both contain the three scalar maps $x\mapsto\lambda
x$ (Section~\ref{sec:prelim}). The classification is computer-assisted; Assumption~(A), stated in
Section~\ref{sec:complete}, says that three kinds of computed data are correct: the canonical forms, the orders
of the automorphism groups (with the flags of self-conjugacy), and the numbers of ``good'' hyperplanes of the
parent codes.

\begin{mainthm}\label{thm:class}
Under Assumption~\textup{(A)} the following hold.
\begin{enumerate}
\item[(a)] Up to weak equivalence there are exactly $13\,485\,816$ Hermitian self-dual $[24,12,8]$ codes over
$\F_4$. Exactly $46\,701$ of them are monomially equivalent to their conjugates, so up to monomial equivalence
there are exactly $26\,924\,931$ such codes.
\item[(b)] Summed over representatives of the weak, respectively monomial, equivalence classes,
\[
\sum_{C}\frac{1}{|\AG(C)|}=\frac{939253247414167}{209848320}\quad\text{and}\quad
\sum_{C}\frac{1}{|\AM(C)|}=\frac{939253247414167}{104924160}.
\]
\item[(c)] Every Hermitian self-dual $[24,12,\ge 8]$ code has minimum weight~$8$. (This part also holds without
Assumption~\textup{(A)}, by Proposition~\ref{prop:covering}.)
\end{enumerate}
\end{mainthm}

By (c) there is no Hermitian self-dual $[24,12,10]$ code; this re-confirms the theorem of Lam and
Pless~\cite{LP90} by an independent computation. Proposition~\ref{prop:covering} gives a second proof, which
needs only the classification of the extremal codes of length~$22$ in~\cite{HM11} and a computation of about
$90$ seconds, and not Assumption~(A).

\begin{maincor}\label{cor:A8}
Under Assumption~\textup{(A)}, the number $A_8$ of codewords of weight $8$ of a Hermitian self-dual $[24,12,8]$
code takes exactly the $27$ values $9\beta$ with $\beta\in\{57,\allowbreak 58,\allowbreak 60,\allowbreak 61,\allowbreak 64,\allowbreak 66,\allowbreak 69,\allowbreak 70,\allowbreak 73,\allowbreak 76,\allowbreak 78,\allowbreak 82,\allowbreak 84,\allowbreak 85,\allowbreak 88,\allowbreak 93,\allowbreak 94,\allowbreak 96,\allowbreak 100,\allowbreak 106,\allowbreak 109,\allowbreak 114,\allowbreak 121,\allowbreak 133,\allowbreak 138,\allowbreak 157,\allowbreak 253\}$, which are precisely the values for which codes were known
by~\cite[Proposition~5.3]{AH23}. The minimum $A_8=513$ is attained by $951\,871$ classes, and the maximum
$A_8=2277$ only by $\F_4\otimes\Gol$.
\end{maincor}

The list also gives the distribution of the automorphism groups (Tables~\ref{tab:aut} and~\ref{tab:largest}):
$99.16\%$ of the classes have only the scalars as automorphisms. Exactly two classes are not generated by their
codewords of weight~$8$; their weight-$8$ words span a subcode of dimension~$11$ (Section~\ref{sec:special}).
All $53$ classes of $[24,12,8]$ codes that we rebuilt from the literature occur in the list
(Table~\ref{tab:published}). On the way we classify the parents:

\begin{mainthm}\label{thm:L22}
Under the parts of Assumption~\textup{(A)} that concern lengths $18$, $20$ and $22$ \textup{(}namely
\textup{(A1)} and \textup{(A2)} for these lengths and \textup{(A3)} for $g_4$ and $g_6$\textup{)}, there are exactly
$194\,242$ Hermitian self-dual $[22,11,6]$ codes up to weak equivalence, and $377\,014$ up to monomial
equivalence.
\end{mainthm}

To the best of our knowledge no count of these codes has been published: \cite[Table~1]{HM11} lists it as
unknown, and more recently \cite[Section~2.1]{AH23} and~\cite[Section~2]{Har24} state that all Hermitian
self-dual codes have been classified up to length~$20$ (and, in~\cite{Har24}, also the extremal codes of
length~$22$, by~\cite{HM11}). The computation reproduces all published counts at lengths up to $22$ (Table~\ref{tab:small}).

\subsection*{Method}
Every Hermitian self-dual code of length $n+2$ and minimum weight $d\ge 4$ arises from a
self-dual code of length $n$ and minimum weight at least $d-2$ by a two-coordinate extension; this reduction is
essentially the classification method of~\cite[Section~2.1]{HM11}, which is similar to that of~\cite{Huf97}
(Remark~\ref{rem:HM}). We generate the $[24,12,8]$ codes from the $194\,664$ classes of $[22,11,\ge 6]$ codes by
canonical augmentation in the sense of McKay~\cite{McK98}, with canonical forms computed by
Traces~\cite{MP14,nauty}. Bouyuklieva and Bouyukliev~\cite{BB12} combined the binary version of this reduction
with canonical augmentation to classify the binary self-dual codes of length~$38$, and checked the result with
mass formulas. Completeness does not rest on the correctness of the acceptance test or of the orbit computations
of the generation algorithm. It is certified by an exact mass identity (Proposition~\ref{prop:mass}): the sum of $1/|\AG(X)|$ over the classes of
codes $X$ of length $n+2$ with $d\ge D$ equals $1/(3\binom{n+2}{2})$ times the sum of $g_D(C')/|\AG(C')|$ over the
classes of parents $C'$, where $g_D(C')$ is the number of hyperplanes of $C'$ whose two-coordinate extension has
minimum weight at least $D$. We prove it by a double count of codes and their reductions. The right-hand side
is computed from the parents alone and agrees exactly with the left-hand side computed from the list. Mass
formulas have certified earlier classifications~\cite[equation~(3)]{HLMT10}, \cite[Lemmas~2 and~3]{HM11}, and double
counting is a standard check of computer classifications~\cite[Chapter~10]{KO06}. Apart from Assumption~(A), every
ingredient of the proof of Theorem~\ref{thm:class} was verified directly, mostly by programs that share no code with the classification
program (Section~\ref{sec:verify}).

For the search we do not enumerate the $24!/|M_{24}|=2\,534\,272\,925\,184\,000$ Golay codes on $24$ labelled
coordinates one by one. For each code $E^*$ of the list we fix a set $T$ of five coordinates. Every Golay code
has exactly one octad that contains~$T$, so we run over the $8$-sets containing~$T$ that the conditions allow as
octads, and extend each of them in all possible ways to a Golay code by a depth-first search with constraint
propagation. The search is organised so that every Golay code is visited exactly once (Section~\ref{sec:frame}).
It was run on the MeluXina cluster in December 2026: $3.35\cdot10^{14}$ search nodes in $6.4\cdot10^4$ CPU hours,
with no solution. Each batch of the computation began with a test of the search program on an instance with known
answer, a variant of the program with a different symmetry reduction repeated the search for a sample of the codes,
and a separate program checked that every code of the list was searched completely and exactly once
(Sections~\ref{sec:run} and~\ref{sec:runchecks}).

\subsection*{Organisation} Section~\ref{sec:prelim} collects known facts, and Section~\ref{sec:reduction} gives the
reduction of the order-$3$ case. Section~\ref{sec:method} presents the method of the classification,
Section~\ref{sec:results} proves Theorems~\ref{thm:class} and~\ref{thm:L22} and describes the codes, and
Section~\ref{sec:verify} lists the checks of the classification and what remains assumed.
Section~\ref{sec:search} describes the search and its checks and proves Theorem~\ref{thm:main}.
 Theorem, table and page numbers of cited papers refer to their arXiv
versions; those of~\cite{Bou04} and~\cite{Huf82} refer to the journal versions.

\section{Preliminaries}\label{sec:prelim}

\subsection{Codes, equivalence and automorphisms}
Let $\F_4=\{0,1,\omega,\ob\}$ with $\ob=\omega^2=\omega+1$, conjugation $a\mapsto\bar a=a^2$ and trace
$\Tr(a)=a+\bar a\in\F_2$. The Hermitian inner product $\langle x,y\rangle=\sum_{j=1}^n x_j\bar y_j$ on $\F_4^n$
is linear in $x$, satisfies $\langle y,x\rangle=\overline{\langle x,y\rangle}$, and is nondegenerate. Since
$a\bar a=a^3=1$ for $a\ne 0$,
\begin{equation}\label{eq:norm}
\langle x,x\rangle\equiv\wt(x)\pmod 2,\qquad\langle x,x\rangle\in\F_2 .
\end{equation}
For a linear code $C\subseteq\F_4^n$, $C^\perp$ is its dual with respect to $\langle\,,\rangle$, and
$\dim C+\dim C^\perp=n$. Throughout, \emph{self-dual} means Hermitian self-dual. By~\eqref{eq:norm} all
codewords of a self-dual code have even weight; conversely a code of dimension $n/2$ all of whose codewords
have even weight is self-dual~\cite{MOSW78}. We write $\cC_n$ for the set of self-dual codes on the labelled
coordinate set $\{1,\dots,n\}$ and $\cC_n(D)$ for the subset of codes with minimum weight $d\ge D$.

For a permutation $\pi$ of $\{1,\dots,n\}$ and $\lambda\in(\F_4^*)^n$ let $m_{\pi,\lambda}$ map $x$ to $y$ with
$y_{\pi(j)}=\lambda_jx_j$. These maps form the monomial group $M_n$ of order $3^nn!$. Let $\tau(x)=\bar x$
coordinatewise; since $\tau m_{\pi,\lambda}\tau=m_{\pi,\bar\lambda}$, the group $\Gamma_n=M_n\rtimes\langle
\tau\rangle$ has order $2\cdot3^n\cdot n!$. Every $g\in\Gamma_n$ preserves weights, maps supports according to its
permutation part, and satisfies $\langle gx,gy\rangle\in\{\langle x,y\rangle,\overline{\langle x,y\rangle}\}$
because $\lambda\bar\lambda=1$; hence $\Gamma_n$ acts on $\cC_n$ and on each $\cC_n(D)$. Codes in the same
$\Gamma_n$-orbit are \emph{weakly equivalent} (this is the weaker equivalence of~\cite{Huf97,HLMT10,HM11}; Roberts
calls it conjugation equivalence~\cite{Rob21}), and codes in the same $M_n$-orbit are \emph{monomially
equivalent}. A \emph{class} is always a $\Gamma_n$-orbit. Let $\AG(C)$ be the stabiliser of $C$ in $\Gamma_n$
and $\AM(C)=\AG(C)\cap M_n$. The scalar maps $x\mapsto\lambda x$, $\lambda\in\F_4^*$, fix every linear code, so
$3$ divides $|\AM(C)|$ and $|\AG(C)|$. In~\cite{HLMT10,HM11} the automorphism group of a code is $\AM(C)$; in~\cite{HM11} it
is called trivial if it consists of the scalars. Put $\bar C=\tau(C)$, and let $\scf(C)=1$ if $\bar C$ is
monomially equivalent to $C$ (then $C$ is \emph{self-conjugate}) and $\scf(C)=0$ otherwise.

\begin{lemma}\label{lem:classes}
Let $C$ be a code of length $n$.
\begin{enumerate}
\item[(a)] $[\AG(C):\AM(C)]=1+\scf(C)$.
\item[(b)] The class of $C$ is a single monomial class if $\scf(C)=1$, and the union of the two monomial classes
of $C$ and $\bar C$ if $\scf(C)=0$.
\item[(c)] For every $\Gamma_n$-invariant set $\mathcal S$ of codes,
\[
|\mathcal S|=|\Gamma_n|\sum_{[C]}\frac{1}{|\AG(C)|}=|M_n|\sum_{[C]_M}\frac{1}{|\AM(C)|},
\]
where the sums run over the classes, respectively monomial classes, in $\mathcal S$, and the number of monomial
classes in $\mathcal S$ is $\sum_{[C]}(2-\scf(C))$.
\end{enumerate}
\end{lemma}

\begin{proof}
$M_n$ has index $2$ in $\Gamma_n=M_n\cup M_n\tau$, and an element of $M_n\tau$ fixes $C$ if and only if $\bar C\in
M_nC$. This gives (a) and (b); (c) follows from the orbit--stabiliser theorem.
\end{proof}

For a $\Gamma_n$-invariant set $\mathcal S$ we call $\mass_\Gamma(\mathcal S)=\sum_{[C]}1/|\AG(C)|$ its
\emph{mass}. By Lemma~\ref{lem:classes}(c), $\sum_{[C]_M}1/|\AM(C)|=2\mass_\Gamma(\mathcal S)$ whatever the
values of $\scf$, and since $3$ divides every $|\AG(C)|$,
\begin{equation}\label{eq:lowerbound}
\#\{\text{classes in }\mathcal S\}\ \ge\ 3\mass_\Gamma(\mathcal S).
\end{equation}
The number of self-dual codes of even length $n$ is~\cite{MOSW78}
\begin{equation}\label{eq:N}
|\cC_n|=N(n):=\prod_{i=0}^{n/2-1}\bigl(2^{2i+1}+1\bigr),\qquad\text{so}\qquad
\mass_\Gamma(\cC_n)=\frac{N(n)}{2\cdot 3^n\cdot n!};
\end{equation}
this formula certified the classifications in~\cite{HLMT10,HM11}. We re-derive it in Remark~\ref{rem:checks}.

\subsection{Weight enumerators at length 24}\label{sec:gleason}
By the Gleason-type theorem for Hermitian self-dual codes~\cite{MMS72,MOSW78}, the weight enumerator of a
self-dual code of length $n$ is a polynomial in $x^2+3y^2$ and $y^2(x^2-y^2)^2$. For $n=24$ and $d\ge8$ it is
therefore determined by $A_8$~\cite[Table~18]{AH23}:
\begin{equation}\label{eq:gleason}
\begin{aligned}
A_{10}&=18216-8A_8, & A_{12}&=156492+28A_8, & A_{14}&=1147608-56A_8,\\
A_{16}&=3736557+70A_8, & A_{18}&=6248088-56A_8, & A_{20}&=4399164+28A_8,\\
A_{22}&=1038312-8A_8, & A_{24}&=32778+A_8 , &&
\end{aligned}
\end{equation}
and $A_w=0$ for odd $w$ and for $w\in\{2,4,6\}$. (We recomputed~\eqref{eq:gleason}.) In particular $A_8\le
2277$, with equality if and only if $A_{10}=0$. Two codewords of minimum weight with the same support are
scalar multiples of each other, and Araya and Harada~\cite[Lemma~3.4]{AH23} combine this with the theorem of
Miezaki, Munemasa and Nakasora~\cite{MMN21} that the supports of the codewords of weight~$8$ form a $1$-design to
show that $9$ divides $A_8$. Hence $A_8=9\beta$ with $1\le\beta\le253$ if $d=8$~\cite[Fact~5.1]{AH23}.

\subsection{The code \texorpdfstring{$\F_4\otimes\Gol$}{F4 x G24}}\label{sec:golay}
Let $\Gol$ be the extended binary Golay code and $\F_4\otimes\Gol=\{a+\omega b:a,b\in\Gol\}$. Rains and Sloane
mention it as an example of a $[24,12,8]$ code~\cite[Section~12.3]{RS98}. We record the facts we use.

Recall that $M_{24}$ denotes the Mathieu group on 24 points. 
It is known to be the automorphism group of $\Gol$.

\begin{proposition}\label{prop:golay}
$\F_4\otimes\Gol$ is a self-dual $[24,12,8]$ code with $A_8=3\cdot759=2277$ and $A_{10}=0$. It is
self-conjugate, and $\AG(\F_4\otimes\Gol)$ is generated by the scalar maps, the permutations in $M_{24}$ and
$\tau$; it is isomorphic to $S_3\times M_{24}$ and has order $6|M_{24}|=1\,468\,938\,240$.
\end{proposition}

\begin{proof}
The code is $\F_4$-linear, since $\omega(a+\omega b)=b+\omega(a+b)$, and has dimension $12$. For
$a,b,a',b'\in\Gol$, $\langle a+\omega b,a'+\omega b'\rangle=a\cdot a'+\ob\,a\cdot b'+\omega\,b\cdot a'+b\cdot b'=0$. The support of $a+\omega b$ is $\supp a\cup\supp b$. If it has
size $8$, every nonzero word among $a,b$ is the octad on this support, so $a+\omega b\in\F_4^*o$ for an octad
$o$; this gives the $3\cdot759$ words of weight $8$. If it had size $10$, then either one of $a,b,a+b$ would be
zero and the other two would be equal, which gives a Golay word of weight $10$, or $a,b,a+b$ would be octads
inside a $10$-set, and then $|a+b|=8$ forces $|\supp a\cap\supp b|=4$ and $|\supp a\cup\supp b|=12>10$. Both
are impossible, so $A_{10}=0$. The code has a binary generator matrix, so $\tau$ fixes it. A monomial
automorphism permutes the supports of the weight-$8$ words, which are the octads, so its permutation part lies in
$\mathrm{Aut}(\Gol)=M_{24}$ (see e.g.~\cite[Section~3.2]{RS98}), and every element of $M_{24}$ is an
automorphism. A diagonal automorphism maps each weight-$8$ word to a scalar multiple, so it is constant on every
octad, hence constant, because any two coordinates lie in a common octad (the octads form a Steiner system
$S(5,8,24)$). Thus
$\AM=Z\times M_{24}$ with $Z$ the scalars, and $\AG=\AM\rtimes\langle\tau\rangle$, where $\tau$ centralises $M_{24}$
and inverts $Z$; so $\AG\cong S_3\times M_{24}$.
\end{proof}

\section{Reduction of the order-3 case}\label{sec:reduction}

Throughout, a \emph{Golay code} is a binary code that is equivalent to the extended binary Golay code $\Gol$ of
Section~\ref{sec:golay}.
The following reduction is assembled from~\cite{Bou04,Huf82,FN12,BDN13}; we include the short elementary arguments.
Let $\phi:\F_4\to\F_2^3$ be the additive map with $\phi(0)=000$, $\phi(1)=011$, $\phi(\omega)=101$,
$\phi(\ob)=110$, the conjugate of the identification used in~\cite{BDN13}. It maps $\F_4$ onto the even-weight
vectors, the cyclic shift $(a,b,c)\mapsto(c,a,b)$ corresponds to multiplication by $\omega$, and
$\phi(a)\cdot\phi(b)=\Tr(a\bar b)$. A \emph{weight-$w$ support} of a code is the support of one of its codewords of
weight $w$.

\begin{theorem}\label{thm:app}
A binary doubly-even self-dual $[72,36,16]$ code with an automorphism of order $3$ exists if and only if there are a
Hermitian self-dual $[24,12,\ge8]$ code $E^*$ and a binary Golay code $G$ on the same $24$ coordinates such that
\textup{(i)} every weight-$8$ support of $E^*$ meets every octad of $G$ in at most $6$ points, \textup{(ii)} no weight-$10$
support of $E^*$ contains an octad of $G$, and \textup{(iii)} no weight-$12$ support of $E^*$ is a dodecad of $G$.
Moreover $E^*$ may be taken from any set of representatives of the classes in $\cC_{24}(8)$.
\end{theorem}

\begin{proof}
Let $C$ be such a code and $\sigma\in\mathrm{Aut}(C)$ of order $3$. By~\cite[Theorem~1.1]{Bou04}, $\sigma$ has no fixed points;
number the coordinates so that its cycles are $(j,j+24,j+48)$. The
elements $e_0=1+\sigma+\sigma^2$ and $e_1=\sigma+\sigma^2$ of $\F_2\langle\sigma\rangle$ are orthogonal idempotents with
sum $1$, so $C=F\oplus E$ with $F=Ce_0$ the subcode fixed by $\sigma$ and $E=Ce_1$ the subcode of words of even weight
on every cycle~\cite[Lemma~2]{Huf82}. Then $F=\{(x,x,x):x\in G\}$ with $G$ a self-orthogonal binary code of length $24$, and
$E=\phi(E^*)$ with $E^*$ an $\F_4$-linear code (since $\sigma$ acts on $E$ as multiplication by $\omega$), which is
Hermitian self-orthogonal because $\Tr(\bar\lambda\langle a,b\rangle)=0$ for all $\lambda$. As
$36=\dim F+2\dim E^*\le12+24$, both are self-dual. Since $\wt(\phi(e))=2\wt(e)$ and $\wt(x,x,x)=3\wt(x)$, the code
$E^*$ has $d\ge8$, and $G$ is doubly-even with $d\ge8$, hence a Golay code (see~\cite[Lemma~3.1]{FN12} for $G$
and~\cite[Section~2.2]{BDN13} for $E^*$). For a doubly-even self-dual code~$C$ these statements are Lemmas~1, 2, 5
and~6 of~\cite{Huf82}, and the closing remark of~\cite{Huf82} notes the present case; a criterion for self-duality
in both directions is stated in~\cite[Theorem~2.2]{Bou04} with reference to~\cite{Huf82}, and
in~\cite[Theorem~2.2]{Bor15} with reference to Yorgov~\cite{Yor83}. For $x\in G$
and $e\in E^*$ with support $s$, the word $(x,x,x)+\phi(e)$ has weight $0$, $3$, $2$ or $1$ on a cycle $j$ according as
$j\notin x\cup s$, $j\in x\setminus s$, $j\in s\setminus x$ or $j\in x\cap s$, so
\[
\wt\bigl((x,x,x)+\phi(e)\bigr)=3|x|+2|s|-4|x\cap s| .
\]
With $|x|\in\{0,8,12,16,24\}$ and $|s|\in\{0,8,10,\dots,24\}$, this is less than $16$ exactly when
$(|x|,|s|,|x\cap s|)$ is $(8,8,7)$, $(8,8,8)$, $(8,10,8)$ or $(12,12,12)$; hence $d(C)\ge16$ if and only if
(i)--(iii) hold. Conversely, for $(E^*,G)$ satisfying (i)--(iii), the code $\{(x,x,x):x\in G\}\oplus\phi(E^*)$ is
self-dual, invariant under the cyclic shift of the three blocks, has all weights $3|x|+2|s|-4|x\cap s|\equiv0\pmod4$,
and has minimum weight at least $16$, hence exactly $16$. Finally, (i)--(iii) depend only on supports, which $g\in\Gamma_{24}$ moves by its permutation
part $\pi$; so $(E^*,G)$ satisfies them if and only if $(gE^*,\pi G)$ does.
\end{proof}

By Theorem~\ref{thm:app}, the order-$3$ case is reduced to the following finite problem: take one code $E^*$ from each
class in $\cC_{24}(8)$ and test it against all Golay codes on its $24$ labelled coordinates. A list of
representatives of the classes is provided, under Assumption~(A), by the classification of
Sections~\ref{sec:method} and~\ref{sec:results}; the theorem of Lam and Pless~\cite{LP90} is not needed as an input,
since the list classifies all codes with $d\ge8$. The number of Golay codes on $24$ labelled coordinates is
$24!/|M_{24}|=2\,534\,272\,925\,184\,000$, and Section~\ref{sec:search} describes how they are tested.

\begin{remark}\label{rem:turyn}
The class of $\F_4\otimes\Gol$ can be excluded beforehand: if $E^*$ is weakly equivalent to $\F_4\otimes\Gol$, then
$C$ is equivalent, by a permutation that normalises $\langle\sigma\rangle$, to a code of the form
$\{(x+b,x+a,x+a+b):x\in G,\ a,b\in G'\}$, which is invariant under the exchange of the first two blocks; together with
$\sigma$ this generates a subgroup $S_3$ of the automorphism group, which is impossible by~\cite[Theorem~2]{BDN13}. We did not use this exclusion: the search of Section~\ref{sec:search} covers all classes, including
that of $\F_4\otimes\Gol$.
\end{remark}

\section{The classification: method}\label{sec:method}

Throughout this section $n\ge2$ is even. For a vector $v$ and a pair $P=\{p<q\}$ of coordinates let
$v_P=(v_p,v_q)\in\F_4^2$; the coordinates outside $P$ are identified with $1,\dots,n$ in increasing order. For a
code $X$ of length $n+2$ and a line $\ell\subset\F_4^2$ let
\[
X^P=\{x\in X:x_P=0\}\ \text{punctured on }P,\qquad
X_{P,\ell}=\{x\in X:x_P\in\ell\}\ \text{punctured on }P .
\]
For $\rho\in\F_4^*$ let $\ell_\rho=\{(a,\rho a):a\in\F_4\}$.

\subsection{Reduction and gluing}

\begin{lemma}\label{lem:plane}
Equip $\F_4^2$ with the Hermitian form.
\begin{enumerate}
\item[(a)] A vector is isotropic if and only if it is $0$ or has two nonzero entries. The isotropic lines are
$\ell_1,\ell_\omega,\ell_{\ob}$, and $\ell^\perp=\ell$ for each of them.
\item[(b)] The isometry group of $\F_4^2$ is the monomial group $M_2$, of order $18$.
\item[(c)] Every nondegenerate Hermitian plane $Q$ over $\F_4$ has an orthonormal basis. Hence there are exactly
$18$ isometries $Q\to\F_4^2$, forming one regular orbit of $M_2$, and $Q$ has exactly three isotropic lines.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\langle u,u\rangle=u_1^3+u_2^3$ vanishes exactly when $u=0$ or both entries of $u$ are nonzero, so an
isotropic line is spanned by some $(1,\rho)$, $\rho\in\F_4^*$; and $\langle(a,\rho a),(b,\rho b)\rangle=a\bar
b(1+\rho^3)=0$.
(b) Monomial maps preserve the form since $\lambda\bar\lambda=1$. An isometry maps the orthonormal basis
$e_1,e_2$ to orthogonal anisotropic vectors, which by (a) are of the form $\lambda e_i,\mu e_k$, and $k\ne i$
because $\langle\lambda e_i,\mu e_i\rangle\ne0$.
(c) If every vector of $Q$ were isotropic, the identity $\langle u+\lambda v,u+\lambda
v\rangle=\Tr(\bar\lambda\langle u,v\rangle)$ for all $\lambda$ would force $\langle u,v\rangle=0$, so $Q$ would
be degenerate. Hence some $u_1$ has $\langle u_1,u_1\rangle=1$. Its orthogonal complement is a line $\F_4u_2$
with $u_2\notin\F_4u_1$, and $\langle u_2,u_2\rangle=1$ since otherwise $u_2$ would lie in the radical. The rest
follows from (a) and (b).
\end{proof}

\begin{lemma}[Reduction]\label{lem:reduction}
Let $X\in\cC_{n+2}$ and let $P$ be a pair of coordinates such that no nonzero codeword of $X$ has its support
in $P$; this holds for every $P$ if $d(X)\ge4$. Put $K=X^P$.
\begin{enumerate}
\item[(a)] $\dim K=n/2-1$ and $K\subseteq K^\perp$.
\item[(b)] Puncturing on $P$ maps $X$ isomorphically onto $K^\perp$, and there is a unique isometry
$\varphi_X:K^\perp/K\to\F_4^2$ such that $X=\{(u,\varphi_X(u+K)):u\in K^\perp\}$, the second component being
placed on~$P$.
\item[(c)] For each isotropic line $\ell$, $X_{P,\ell}$ is the preimage of the line $\varphi_X^{-1}(\ell)$ in
$K^\perp$. The three codes $X_{P,\ell}$ are self-dual and distinct, contain $K$ as a hyperplane, and are all the
self-dual codes that contain $K$.
\item[(d)] $d(X_{P,\ell})\ge d(X)-2$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $x\mapsto x_P$ were not onto $\F_4^2$, some $v\ne0$ would be orthogonal to all $x_P$, and the vector equal to
$v$ on $P$ and to $0$ elsewhere would be a nonzero word of $X^\perp=X$ with support in $P$. So the map is onto,
and its kernel, which puncturing maps injectively onto $K$, has dimension $(n+2)/2-2$. Inner products of words
that vanish on $P$ do not change under puncturing, so $K\subseteq K^\perp$. Puncturing $\eta$ is injective on
$X$, and $\langle\eta x,\eta k\rangle=\langle x,k\rangle=0$ for $x,k\in X$ with $k_P=0$; so $\eta(X)\subseteq
K^\perp$, with equality by dimension. The map $\eta x\mapsto x_P$ is linear and onto with kernel $K$, and
$0=\langle x,y\rangle=\langle\eta x,\eta y\rangle+\langle x_P,y_P\rangle$ for $x,y\in X$ shows that it induces an
isometry $\varphi_X$ of the nondegenerate plane $K^\perp/K$ onto $\F_4^2$. This proves (a) and (b). In (c),
$X_{P,\ell}=\{u\in K^\perp:\varphi_X(u+K)\in\ell\}$ has dimension $n/2$ and is totally isotropic, since
$\varphi_X$ is an isometry. Conversely, a self-dual code $C\supseteq K$ satisfies $K\subseteq C\subseteq
K^\perp$, and $C/K$ is an isotropic line of $K^\perp/K\cong\F_4^2$, which has exactly three of them. Part (d) is
clear.
\end{proof}

\begin{lemma}[Gluing]\label{lem:gluing}
Let $C'\in\cC_n$ and let $K'$ be a hyperplane of $C'$. Then $K'^\perp/K'$ is a nondegenerate Hermitian plane.
For each of the $18$ isometries $\varphi:K'^\perp/K'\to\F_4^2$ the code
\[
E_\varphi(K')=\{(u,\varphi(u+K')):u\in K'^\perp\}\subseteq\F_4^{n+2}
\]
is self-dual; its shortened code at $P_0=\{n+1,n+2\}$ is $K'$, and $E_\varphi(K')_{P_0,\varphi(C'/K')}=C'$. Every
$X\in\cC_{n+2}$ whose codewords vanishing on $P_0$ are exactly the words of $K'\oplus 0$ equals
$E_{\varphi_X}(K')$. The $18$ codes $E_\varphi(K')$ are distinct and are permuted regularly by the monomial maps
of the last two coordinates.
\end{lemma}

\begin{proof}
$\dim K'^\perp=n/2+1$, and the radical of $K'^\perp/K'$ is $(K'^\perp\cap K')/K'=0$. The code $E_\varphi(K')$ has
dimension $n/2+1$, and $\langle(u,\varphi[u]),(v,\varphi[v])\rangle=\langle u,v\rangle+\langle u,v\rangle=0$,
where $[u]=u+K'$. Its words vanishing on $P_0$ are those with $u\in K'$, and its words with last part in
$\varphi(C'/K')$ are those with $u\in C'$. If $X\cap(\F_4^n\oplus0)=K'\oplus0$, then $x\mapsto x_{P_0}$ is onto
$\F_4^2$ by dimension, so no nonzero word of $X$ has support in $P_0$ (it would be orthogonal to all of
$\F_4^2$), and Lemma~\ref{lem:reduction}(b) gives $X=E_{\varphi_X}(K')$. The last statement follows from
Lemma~\ref{lem:plane}(c).
\end{proof}

\begin{remark}\label{rem:HM}
Harada and Munemasa~\cite[Section~2.1]{HM11} classify by the following observation, which they describe as
similar to~\cite{Huf97}: if $C$ is a self-dual $[n,n/2,d]$ code with $d\ge4$, then $C_0=\{x\in
C:x_{n-1}=x_n\}$ has dimension $n/2-1$, and if some codeword of weight $d$ has $x_{n-1}=x_n\ne0$, then $C_0$
punctured on the last two coordinates is a self-dual $[n-2,n/2-1,d-2]$ code. This is
Lemma~\ref{lem:reduction} for the line $\ell_1$ (every isotropic line becomes $\ell_1$ after rescaling one
coordinate) and a suitable pair. Lemmas~\ref{lem:reduction} and~\ref{lem:gluing} add that every pair and every
isotropic line can be used, and that the reduction is inverted exactly by the $18$ gluings; the mass identity
below depends on both facts.
\end{remark}

\subsection{The extension criterion}

\begin{proposition}\label{prop:weights}
In the situation of Lemma~\ref{lem:gluing}, for $u\in K'^\perp$,
\[
\wt\bigl(u,\varphi(u+K')\bigr)=\wt(u)+\varepsilon(u),\qquad
\varepsilon(u)=\begin{cases}0,&u\in K',\\1,&\wt(u)\text{ odd},\\2,&u\notin K',\ \wt(u)\text{ even}.\end{cases}
\]
In particular all $18$ codes $E_\varphi(K')$ have the same weight distribution, which depends only on $K'$.
\end{proposition}

\begin{proof}
$\varphi[u]=0$ if and only if $u\in K'$, $\langle\varphi[u],\varphi[u]\rangle=\langle u,u\rangle$, and the
nonzero vectors of $\F_4^2$ have weight $1$ or $2$; apply~\eqref{eq:norm} on both sides.
\end{proof}

\begin{definition}\label{def:good}
Let $D\ge4$ be even and $C'\in\cC_n$. A hyperplane $K'$ of $C'$ is \emph{$D$-good} if $d(E_\varphi(K'))\ge D$ for
one, equivalently every, isometry $\varphi$. We write $g_D(C')$ for the number of $D$-good hyperplanes of $C'$. It
depends only on the class of $C'$: every $g\in\Gamma_n$ maps $K'^\perp$ onto $(gK')^\perp$ and $K'$ onto $gK'$ and
preserves weights, so by Proposition~\ref{prop:weights} the extensions of $K'$ and of $gK'$ have the same weight
distribution.
\end{definition}

\begin{proposition}[Extension criterion]\label{prop:criterion}
Let $D\ge4$ be even, $C'\in\cC_n$, $K'$ a hyperplane of $C'$ and $x\in K'^\perp\setminus C'$. Then $K'$ is
$D$-good if and only if
\textup{(i)} $d(C')\ge D-2$, \textup{(ii)} $K'$ contains no word of weight $D-2$, and \textup{(iii)} every vector
of the coset $x+C'$ has weight at least $D-2$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:weights}, $K'$ is $D$-good if and only if $\wt(u)+\varepsilon(u)\ge D$ for all nonzero
$u\in K'^\perp$. On $K'\setminus0$ this says $\wt(u)\ge D$; on $C'\setminus K'$, where weights are even and
$\varepsilon=2$, it says $\wt(u)\ge D-2$; on $K'^\perp\setminus C'$ it says $\wt(u)\ge D-2$ for even and $\wt(u)\ge
D-1$ for odd weights, that is, $\wt(u)\ge D-2$, as $D$ is even. The first two conditions together are (i) and
(ii), since all weights in $K'\subseteq C'$ are even. Since $K'^\perp=C'\oplus\F_4x$ and $\wt(\lambda x+c)=\wt(x+\lambda^{-1}c)$, the three cosets $\lambda x+C'$
have the same minimum weight, so the third condition is (iii).
\end{proof}

By Lemma~\ref{lem:reduction}(d) the parents of a $[24,12,8]$ code are $[22,11,\ge6]$ codes, and a hyperplane
$K'$ of such a code $C'$ is $8$-good if and only if $K'$ has no word of weight $6$ and every vector of $x+C'$ has
weight at least $6$.

\subsection{The mass identity}

\begin{proposition}\label{prop:mass}
Let $n\ge2$ and $D\ge4$ be even. Then $|\cC_{n+2}(D)|=6\sum_{C'\in\cC_n(D-2)}g_D(C')$, and for every set $\cP$
of representatives of the classes in $\cC_n(D-2)$,
\begin{equation}\label{eq:mass}
\mass_\Gamma\bigl(\cC_{n+2}(D)\bigr)=\sum_{[X]}\frac{1}{|\AG(X)|}
=\frac{1}{3\binom{n+2}{2}}\sum_{C'\in\cP}\frac{g_D(C')}{|\AG(C')|},
\end{equation}
where the first sum runs over the classes in $\cC_{n+2}(D)$. The same holds for monomial classes with $\AM$ in
place of $\AG$.
\end{proposition}

\begin{proof}
Let $\Omega$ be the set of triples $(X,P,\ell)$ with $X\in\cC_{n+2}(D)$, $P$ a pair of coordinates and
$\ell\subset\F_4^P$ an isotropic line. Every pair and line is admissible in Lemma~\ref{lem:reduction} because
$d(X)\ge D\ge 4$, and there are three isotropic lines, so $|\Omega|=3\binom{n+2}{2}|\cC_{n+2}(D)|$. Let $\Psi$ be the
set of quadruples $(P,C',K',\varphi)$ with $P$ a pair of coordinates, $C'\in\cC_n(D-2)$, $K'$ a $D$-good
hyperplane of $C'$ and $\varphi:K'^\perp/K'\to\F_4^P$ an isometry; by Lemma~\ref{lem:plane}(c),
$|\Psi|=18\binom{n+2}{2}\sum_{C'\in\cC_n(D-2)}g_D(C')$. Define
\begin{gather*}
\alpha:\Omega\to\Psi,\quad (X,P,\ell)\mapsto(P,X_{P,\ell},X^P,\varphi_X),\\
\beta:\Psi\to\Omega,\quad (P,C',K',\varphi)\mapsto\bigl(E_\varphi(K'),P,\varphi(C'/K')\bigr),
\end{gather*}
where in $\beta$ the last two coordinates of $E_\varphi(K')$ are placed on $P$. The map $\alpha$ lands in $\Psi$:
$X_{P,\ell}$ is self-dual with $d\ge D-2$ and contains $X^P$ as a hyperplane (Lemma~\ref{lem:reduction}(c),(d)),
and $X^P$ is $D$-good because $X=E_{\varphi_X}(X^P)$ has $d\ge D$ (Lemma~\ref{lem:reduction}(b) and
Proposition~\ref{prop:weights}). The map $\beta$ lands in $\Omega$ because $E_\varphi(K')$ is self-dual
(Lemma~\ref{lem:gluing}) with $d\ge D$, and $\varphi(C'/K')$ is an isotropic line. By Lemma~\ref{lem:gluing}, the
code $E_\varphi(K')$ has shortened code $K'$, isometry $\varphi$ and parent $C'$ through $\varphi(C'/K')$, so
$\alpha\beta=\mathrm{id}$; by Lemma~\ref{lem:reduction}(b),(c), $X=E_{\varphi_X}(X^P)$ and
$\ell=\varphi_X(X_{P,\ell}/X^P)$, so $\beta\alpha=\mathrm{id}$. Hence $|\Omega|=|\Psi|$, which is the first
statement. The function $g_D$ is constant on classes, so Lemma~\ref{lem:classes}(c) gives
$\sum_{C'\in\cC_n(D-2)}g_D(C')=|\Gamma_n|\sum_{C'\in\cP}g_D(C')/|\AG(C')|$ and
$|\cC_{n+2}(D)|=|\Gamma_{n+2}|\mass_\Gamma(\cC_{n+2}(D))$. Since $|\Gamma_{n+2}|/|\Gamma_n|=9(n+1)(n+2)$ and
$6/(9(n+1)(n+2))=1/(3\binom{n+2}{2})$, \eqref{eq:mass} follows. The ratio $|M_{n+2}|/|M_n|$ is the same.
\end{proof}

In this double count every labelled code $X\in\cC_{n+2}(D)$ is counted exactly $3\binom{n+2}{2}$ times, once
for each pair and isotropic line (equivalently, each pair and each ratio $\rho\in\F_4^*$); this number does not
depend on $X$, and automorphism groups enter only through the orbit--stabiliser theorem. Each pair $(C',K')$ with
$K'$ good is counted $18\binom{n+2}{2}$ times. At $n+2=24$ and $D=8$ the factor is $3\cdot276=828$:
\begin{equation}\label{eq:mass24}
\mass_\Gamma\bigl(\cC_{24}(8)\bigr)=\frac{1}{828}\sum_{C'\in\cP_{22}}\frac{g_8(C')}{|\AG(C')|},
\end{equation}
where $\cP_{22}$ is a set of representatives of the classes of $[22,11,\ge6]$ codes.

\begin{remark}\label{rem:checks}
(a) If a code $X\in\cC_{n+2}$ has a nonzero word supported on $P_0=\{n+1,n+2\}$, then this word is a multiple
of $(0,\dots,0,1,c)$ with $c\in\F_4^*$ by Lemma~\ref{lem:plane}(a), and $X=X''\oplus\ell_c$ with $X''\in\cC_n$. Counting
these $3N(n)$ codes separately and the others with Lemmas~\ref{lem:reduction} and~\ref{lem:gluing} at the pair
$P_0$ gives $N(n+2)=3N(n)+\tfrac13\cdot18\cdot N(n)\cdot\tfrac{2^n-1}{3}=(2^{n+1}+1)N(n)$, and with $N(2)=3$
the formula~\eqref{eq:N}.
(b) We checked Lemmas~\ref{lem:reduction} and~\ref{lem:gluing}, Propositions~\ref{prop:weights}
and~\ref{prop:criterion} and the first identity of Proposition~\ref{prop:mass} by brute force on all labelled
self-dual codes of lengths up to $8$, with a program independent of the classification program; for instance
$|\cC_6(4)|=486=6\cdot81$ and $|\cC_8(4)|=65610=6\cdot10935$.
(c) The completeness criterion of~\cite[Lemma~3]{HM11} counts pairs consisting of a code of minimum weight at
most~$d$ and a codeword of weight~$d$. Identity~\eqref{eq:mass} counts pairs consisting of a code and a reduction instead, which is
what makes it suitable for the generation step.
\end{remark}

\subsection{Canonical forms}\label{sec:canon}
For a code $C$ of length $n$ let $W(C)$ be the least $w$ such that the codewords of weight at most $w$ span $C$,
and $\mathcal W(C)$ the set of nonzero codewords of weight at most $W(C)$. The \emph{code graph} $G_C$ is the
vertex-coloured directed graph with $3n$ coordinate vertices $(j,t)$, $1\le j\le n$, $t\in\mathbb Z/3$, standing
for the entry $\omega^t$ at coordinate $j$, with arcs $(j,t)\to(j,t+1)$, and with one vertex of a second colour
for each $w\in\mathcal W(C)$, adjacent to $(j,t)$ if and only if $w_j=\omega^t$. (For Traces, each arc is
replaced by a path through two vertices of two further colours, which encodes its direction in an undirected
graph.)

\begin{lemma}\label{lem:graph}
The group of colour-preserving automorphisms of $G_C$ is isomorphic to $\AM(C)$.
\end{lemma}

\begin{proof}
The map $m_{\pi,\lambda}\in\AM(C)$ with $\lambda_j=\omega^{c_j}$ induces $(j,t)\mapsto(\pi(j),t+c_j)$, which
preserves the directed $3$-cycles, together with the permutation it induces on $\mathcal W(C)$. Conversely, a
colour-preserving automorphism permutes the directed $3$-cycles by rotations, $(j,t)\mapsto(\pi(j),t+c_j)$, which
defines a monomial map $m$; a codeword vertex is determined by its neighbourhood, so $m$ maps $\mathcal W(C)$
onto itself and hence fixes $C=\langle\mathcal W(C)\rangle$; if $m$ is the identity, so is the automorphism.
\end{proof}

Let $\kappa$ be a canonical labelling of vertex-coloured graphs; we use Traces~\cite{MP14,nauty}. From
$\kappa(G_C)$ we read off a monomial map $\mu_C$: the coordinates are ordered by the least canonical position of
their three vertices, and coordinate $j$ is scaled so that its least vertex stands for the entry $1$. Let
$\can_M(C)$ be the reduced row echelon form of $\mu_C(C)$, let $\can_\Gamma(C)$ be the lexicographically smaller
of $\can_M(C)$ and $\can_M(\bar C)$, with the corresponding map $\mu^\Gamma_C\in\Gamma_n$, and let
$\scf(C)=1$ if and only if $\can_M(C)=\can_M(\bar C)$. The program also returns generators of $\AG(C)$ (the
automorphisms of $G_C$ found by Traces, converted to monomial maps, and, if $\scf(C)=1$, one
conjugate-monomial map; each is verified to fix $C$) and the order $|\AG(C)|=|\mathrm{Aut}(G_C)|(1+\scf(C))$.
We use the following properties.
\begin{enumerate}
\item[(CL1)] $\mu^\Gamma_C\in\Gamma_n$ and $\mu^\Gamma_C(C)=\can_\Gamma(C)$.
\item[(CL2)] $\can_M(gC)=\can_M(C)$ and $\can_M(g\bar C)=\can_M(\bar C)$ for all $g\in M_n$; hence
$\can_\Gamma(gC)=\can_\Gamma(C)$ for all $g\in\Gamma_n$, and $\scf(C)$ is computed correctly.
\item[(CL3)] The returned generators generate $\AG(C)$, and the returned order is $|\AG(C)|$.
\end{enumerate}
(CL1) holds by construction. If $g\in M_n$, the map that $g$ induces on the vertices is a colour-preserving
isomorphism $G_C\to G_{gC}$, so $\kappa(G_C)=\kappa(G_{gC})$ if $\kappa$ is a canonical labelling. Moreover
$\mu_C(C)$ is determined by the labelled graph $\kappa(G_C)$: order the coordinate $3$-cycles by their least
vertices, call the least vertex of each cycle $1$ and its successor $\omega$, and take the span of the words given
by the codeword vertices. Hence (CL2) holds if $\kappa$ is a canonical labelling, and (CL3) holds, by
Lemma~\ref{lem:graph}, if the generators and the order of $\mathrm{Aut}(G_C)$ are computed correctly. These are
properties of software, which we have tested extensively (Section~\ref{sec:verify}) but not proved. Traces returns
the group order exactly if it is below $10^{10}$, and otherwise as a mantissa with a power of~$10$; in that case the
program recomputes the canonical labelling and the order with nauty, multiplying the indices that nauty reports for
its stabiliser chain in exact integer arithmetic. The switch
depends only on the order, a class invariant, so the combined map is still a canonical labelling. Among the codes
of $\cL_{18},\dots,\cL_{24}$ only two, of length $18$ and with $d=2$, have $|\AM(C)|\ge10^{10}$ (the lists of
lengths at most $18$ were computed with nauty throughout).

\subsection{Canonical augmentation}\label{sec:augment}
Fix an even $D\ge4$ (in our application $D=8$). A \emph{removal} of a code $X$ of length $n+2$ is a pair
$r=(P,\ell)$ of a coordinate pair $P$ and an isotropic line $\ell\subset\F_4^P$; there are $3\binom{n+2}{2}$ of
them, and the \emph{parent} of $X$ at $r$ is $p(X,r)=X_{P,\ell}$. The group $\Gamma_{n+2}$ acts on removals:
$m_{\pi,\lambda}\tau^e$ maps $(\{i<j\},\ell_\rho)$ to $(\{\pi(i),\pi(j)\},\ell_{\rho'})$ with
$\rho'=\lambda_j\lambda_i^{-1}\rho^{2^e}$ if $\pi(i)<\pi(j)$, and to $(\{\pi(i),\pi(j)\},\ell_{\rho'^{-1}})$
otherwise. Since $\{y\in gX:y_{gP}\in g\ell\}=g\{x\in X:x_P\in\ell\}$, $p(gX,gr)$ is weakly equivalent to
$p(X,r)$. Let
$f_1(X,r)$ be the number of one-dimensional subspaces $\F_4v\subseteq X$ with $\wt(v)=D$ and $v_P\in\ell\setminus
0$, and $f_2(X,r)$ the same number for $\wt(v)=D+2$. Both are invariant: $f_k(gX,gr)=f_k(X,r)$.

\begin{lemma}\label{lem:f1}
If $d(X)\ge D$, then $f_1(X,r)=A_{D-2}(p(X,r))/3$.
\end{lemma}

\begin{proof}
A word $x\in X$ with $x_P\in\ell$ whose puncture has weight $D-2$ has weight at most $D$, hence exactly $D$, and
then $x_P\in\ell\setminus0$; conversely such a word punctures to weight $D-2$.
\end{proof}

Order the removals by a fixed integer key. Let $T_1(X)$ be the set of removals at which $f_1(X,\cdot)$ is
maximal, $T_2(X)$ the subset of $T_1(X)$ at which $f_2(X,\cdot)$ is maximal, $r^*(X)$ the removal that $\mu^\Gamma_X$
maps to the least element of $\mu^\Gamma_X(T_2(X))$, and $m(X)=\AG(X)\,r^*(X)$, an orbit of removals. By
(CL1), (CL2) and the invariance of $f_1,f_2$, the map $X\mapsto m(X)$ is equivariant: $m(gX)=g\,m(X)$ for
$g\in\Gamma_{n+2}$. (Indeed $\mu^\Gamma_{gX}g=a\,\mu^\Gamma_X$ for some $a\in\AG(\can_\Gamma X)$, so $r^*(gX)$ lies
in $g\,\AG(X)r^*(X)$.)

\emph{Generation.} Let $\cP$ be a list of codes of length $n$ with $d\ge D-2$. For each $C'\in\cP$, compute its
$D$-good hyperplanes, their orbits under the group generated by the computed generators of $\AG(C')$, and, for one
representative $K'$ of each orbit, the candidate $E=E_{\varphi_0}(K')$ for the following isometry $\varphi_0$.
Let $x\in K'^\perp\setminus C'$, let $c_0$ be the first vector of the reduced echelon basis of $C'$ with
$\nu=\langle x,c_0\rangle\ne0$, and if $\wt(x)$ is even replace $x$ by $x+\lambda c_0$ with
$\Tr(\bar\lambda\nu)=1$; this changes neither $K'=C'\cap x^\perp$ nor $\nu$, and makes $\langle x,x\rangle=1$.
Then $y=\bar\nu x+c_0$ satisfies $\langle y,y\rangle=1$ and $\langle x,y\rangle=0$, so $\varphi_0([x])=(1,0)$ and
$\varphi_0([y])=(0,1)$ define an isometry, and $E=\langle(x\,|\,1,0),(y\,|\,0,1),(K'\,|\,0,0)\rangle$. As
$[c_0]=\bar\nu[x]+[y]$ is mapped to $(\bar\nu,1)\in\ell_\nu$, the removal $r_0=(P_0,\ell_\nu)$ satisfies
$p(E,r_0)=C'$. The candidate is \emph{accepted} if $r_0\in m(E)$, and then $\can_\Gamma(E)$ is output with $|\AG(E)|$. The test runs in three
stages: (1) compute $f_1(E,\cdot)$ on all removals; reject if some value exceeds $f_1(E,r_0)$, accept if $r_0$ is
the only maximiser; (2) compute $f_2$ on $T_1(E)$; reject if $r_0\notin T_2(E)$, accept if $T_2(E)=\{r_0\}$;
(3) compute the canonical labelling of $E$ and $r^*(E)$, and accept if and only if $r^*(E)$ lies in the orbit of
$r_0$ under the computed generators of $\AG(E)$. Since $m(E)\subseteq T_2(E)\subseteq T_1(E)$, these stages decide
exactly whether $r_0\in m(E)$ when (CL3) holds.

\begin{theorem}[cf.~\cite{McK98}]\label{thm:augment}
Assume \textup{(CL1)}--\textup{(CL3)} for all codes in $\cC_n(D-2)\cup\cC_{n+2}(D)$, and that the good
hyperplanes and the values of
$f_1,f_2$ are computed correctly. If $\cP$ contains exactly one code from each class in $\cC_n(D-2)$, then the
accepted candidates contain exactly one code from each class in $\cC_{n+2}(D)$.
\end{theorem}

\begin{proof}
\emph{Existence.} Let $X\in\cC_{n+2}(D)$ and $r=(P,\ell)\in m(X)$. The parent $p(X,r)$ lies in $\cC_n(D-2)$, so
there is $g_1\in\Gamma_{n+2}$ that maps $P$ to $P_0$ and such that the parent of $X_1=g_1X$ at $r_1=g_1r$ is the
representative $C'\in\cP$ (an element of $\Gamma_n$ acting on the first $n$ coordinates is extended to the last
two by the same power of $\tau$). The shortened code of $X_1$ at $P_0$ is a $D$-good hyperplane of $C'$
(Lemma~\ref{lem:reduction}(b),(c) and Proposition~\ref{prop:weights}); let $\sigma\in\AG(C')$ map it to the chosen representative $K'$ of its orbit, and
extend $\sigma$ to $\hat\sigma\in\Gamma_{n+2}$ in the same way. Then $X_2=\hat\sigma X_1$ has shortened code $K'$
and parent $C'$ at $r_2=\hat\sigma r_1$, so $X_2=E_{\varphi_2}(K')$ by Lemma~\ref{lem:gluing}, while the candidate
is $E=E_{\varphi_0}(K')$. The monomial map $t=\varphi_2\varphi_0^{-1}$ of the last two coordinates maps $E$ to
$X_2$ and the line $\varphi_0(C'/K')$ to $\varphi_2(C'/K')$, the line of $X_2$ at $P_0$ with parent $C'$; so
$tr_0=r_2$. Hence $h=(\hat\sigma g_1)^{-1}t$ satisfies $hE=X$ and $hr_0=r$, and $r_0\in h^{-1}m(X)=m(E)$: the
candidate $E$, which is weakly equivalent to $X$, is accepted.

\emph{Uniqueness.} Let accepted candidates $E_i$ built from $(C'_i,K'_i)$ with removals $r_0^{(i)}$, $i=1,2$,
satisfy $gE_1=E_2$. Then $gr_0^{(1)}\in m(E_2)=\AG(E_2)r_0^{(2)}$, so some $g'\in\AG(E_2)g$ maps $(E_1,r_0^{(1)})$ to
$(E_2,r_0^{(2)})$. It fixes $P_0$ setwise, and its restriction to the first $n$ coordinates maps $C'_1$ to $C'_2$
and $K'_1$ to $K'_2$. Hence $C'_1=C'_2=:C'$, the restriction lies in $\AG(C')$, and $K'_1,K'_2$ lie in the same
orbit; as one representative per orbit is used, $K'_1=K'_2$ and $E_1=E_2$.
\end{proof}

Theorem~\ref{thm:augment} explains the design of the generation step, but the completeness of our list does
not depend on it, except through the counts $g_D$: it is certified by Theorem~\ref{thm:complete} below, which
needs much less. If (CL3) failed for a parent, its hyperplane orbits would be too fine and a class could be output
twice; this is excluded for the output by the pairwise distinctness of the stored canonical forms. If (CL3) failed
in stage~(3), a class could be lost; this would be detected by the mass identity. The counts $g_D$, on the other
hand, are computed by the routine that also enumerates the good hyperplanes of the generation step, so an error of
that routine that depends only on the class of the extended code would not be detected
(Section~\ref{sec:assumed}); this is why they are part of Assumption~(A).

\subsection{The completeness criterion}\label{sec:complete}

\begin{theorem}\label{thm:complete}
Let $D\ge4$ be even, and let $\cP$ and $\cL$ be finite lists of codes of lengths $n$ and $n+2$, each code $C$
with a positive integer $a(C)$ attached. Assume:
\begin{enumerate}
\item[(H1)] every code in $\cL$ lies in $\cC_{n+2}(D)$;
\item[(H2)] no two codes in $\cL$ are weakly equivalent;
\item[(H3)] $a(X)=|\AG(X)|$ for every $X\in\cL$;
\item[(H4)] $\cP$ contains exactly one code from each class in $\cC_n(D-2)$, and $a(C')=|\AG(C')|$ for every
$C'\in\cP$;
\item[(H5)] $\displaystyle\sum_{X\in\cL}\frac1{a(X)}=\frac{1}{3\binom{n+2}{2}}\sum_{C'\in\cP}\frac{g_D(C')}{a(C')}$.
\end{enumerate}
Then $\cL$ contains exactly one code from each class in $\cC_{n+2}(D)$.
\end{theorem}

\begin{proof}
By (H4) and Proposition~\ref{prop:mass} the right-hand side of (H5) is $\mass_\Gamma(\cC_{n+2}(D))$. By
(H1)--(H3) the left-hand side is the sum of $1/|\AG(X)|$ over a set of distinct classes in $\cC_{n+2}(D)$. All
terms are positive, so this set contains every class.
\end{proof}

In the same way, by~\eqref{eq:N}, a list of pairwise weakly inequivalent self-dual codes of length $n$ with
correct automorphism group orders is complete if and only if $\sum1/|\AG(C)|=N(n)/(2\cdot3^n\cdot n!)$.

We apply this to the lists computed by our program: the list $\cL_{18}$ of all self-dual codes of length $18$,
the list $\cL_{20}$ of codes of length $20$ with $d\ge4$, the list $\cL_{22}$ of codes of length $22$ with $d\ge6$,
and the final list $\cL_{24}$ of codes of length $24$ with $d\ge8$. Each code is stored as its canonical form
$\can_\Gamma(C)$ (for $\cL_{18}$ computed with nauty in place of Traces, Section~\ref{sec:impl}) together with the
computed values of $|\AG(C)|$, $d$ and $\scf(C)$.

\begin{assumption}
\textup{(A1)} For $n\in\{18,20,22,24\}$ and every code $C$ stored in $\cL_n$, $\can_\Gamma(gC)=C$ for all
$g\in\Gamma_n$, where $\can_\Gamma$ is the canonical form with which $\cL_n$ was computed.
\textup{(A2)} The stored values of $|\AG(C)|$ and $\scf(C)$ of these codes are correct.
\textup{(A3)} The values $g_4$, $g_6$ and $g_8$ computed by the program for the codes of $\cL_{18}$, $\cL_{20}$
and $\cL_{22}$, respectively, are correct.
\end{assumption}

Assumption~(A) concerns only the canonical labelling, the automorphism group computations and the hyperplane
counts: (A1) and (A2) would follow from (CL1)--(CL3) for the codes of the classes concerned, since a stored code is
$\can_\Gamma(E)$ for the code $E$ on which its values were computed. The other hypotheses of
Theorem~\ref{thm:complete} are verified directly (Sections~\ref{sec:results} and~\ref{sec:verify}): (H1) and its
analogues by programs independent of the classification program for all four lists, and (H5) by exact rational
arithmetic. Hypothesis (H2) follows from (A1) and the verified pairwise distinctness of the stored codes: if two
stored codes satisfied $C_2=gC_1$, then $C_1=\can_\Gamma(gC_1)=\can_\Gamma(C_2)=C_2$. The orders in (H3) and (H4),
and the numbers of codes with $\scf=1$, are those of (A2). Large parts of Assumption~(A) were also tested by
independent computations (Section~\ref{sec:verify}).

\subsection{Implementation and the computation}\label{sec:impl}
The program, written in C, represents vectors of length at most $32$ by pairs of bit masks and links the
nauty/Traces~2.8.8 library~\cite{MP14,nauty}. It finds the low-weight codewords of a self-dual code from two
disjoint information sets: the complement of an information set of a self-dual code is an information set, and a
word of weight at most $w$ has weight at most $\lfloor w/2\rfloor$ on one of the two, so it is a combination of at
most $\lfloor w/2\rfloor$ rows of a generator matrix that is systematic on that set. The hyperplanes of a parent $C'$ correspond to the points of the projective space of
syndromes $s=(\langle x,c_i\rangle)_i$, where $c_1,\dots,c_{n/2}$ is a basis of $C'$; condition (iii) of
Proposition~\ref{prop:criterion} is tested by marking the syndromes of all vectors of weight at most $D-3$, and
condition (ii) by testing $\sum_ia_i\bar s_i\ne0$ for every word $\sum_ia_ic_i$ of weight $D-2$. For each candidate
the program checks that $f_1(E,r_0)=A_{D-2}(C')/3$ (Lemma~\ref{lem:f1}).

The lists of lengths $4,6,\dots,18$ are those of a simpler mode of the same program, which extends one
representative of every orbit of $4$-good hyperplanes of every parent, adds the direct sums with the code of
length~$2$ (these are the codes with $d=2$, Remark~\ref{rem:checks}(a)), and removes duplicates by canonical forms
computed with nauty in place of Traces: started again from the code of length~$2$, this mode reproduces the stored
lists exactly within a minute. $\cL_{18}$ is certified by the closed mass formula; $\cL_{20}$ (2223 classes) and
$\cL_{22}$ ($194\,664$ classes) were obtained by canonical augmentation with $D=4$ and $D=6$, in 19 and 954 CPU
seconds. The main run extended the $194\,664$ parents in $779$ chunks of $250$ parents (the last one smaller), with
four worker processes on one $4$-core virtual machine, in November 2026; it took $119.6$ CPU hours ($33$ hours elapsed). The parents have $11\,905\,030\,230$ good hyperplanes in
$11\,121\,373\,080$ orbits, that is, candidates; $22\,351\,005$ candidates survived stage~(1), $5\,783\,699$ survived
stage~(2), stage~(3) was needed for $1\,488\,928$ candidates, and $13\,485\,816$ candidates were accepted. No
chunk produced a duplicate canonical form. Stage~(1) took $80\%$ of the CPU time ($31\,\mu$s per candidate). The
values $g_8$ of the parents were computed separately by the same program in a counting mode, in $8851$ CPU
seconds. Every accepted code has a canonical parent of minimum weight $6$; this is forced, since for a parent with
$d=8$ we have $f_1(E,r_0)=A_6/3=0$ by Lemma~\ref{lem:f1}, whereas $f_1(E,\cdot)$ is positive at some removal
because $E$ has codewords of weight~$8$ ($d(E)=8$ by Proposition~\ref{prop:covering}(b)). Only $26\,776$ of the parents are the canonical parent of some
code.

\section{The classification: results}\label{sec:results}

\subsection{Proof of Theorems~\ref{thm:class} and~\ref{thm:L22}}\label{sec:proof}
Table~\ref{tab:chain} lists the exact masses along the chain. The codes of all four lists were checked to be
self-dual with the stated minimum weights by independent programs, and the stored canonical forms in each list
are pairwise distinct. The list $\cL_{18}$ has $230$ classes and $\sum1/|\AG(C)|=N(18)/(2\cdot3^{18}\cdot18!)$
exactly, and for each of the three extension steps the two sides of (H5) are equal as rational numbers, where
the right-hand side uses the computed values of $g_D$. Under Assumption~(A), $\cL_{18}$ is therefore complete by
the remark after Theorem~\ref{thm:complete}, and Theorem~\ref{thm:complete} applies three times: $\cL_{20}$,
$\cL_{22}$ and $\cL_{24}$ are complete and irredundant sets of representatives of the classes in $\cC_{20}(4)$,
$\cC_{22}(6)$ and $\cC_{24}(8)$.

\begin{table}[htbp]
\centering
\caption{The chain of exact mass identities. For each step $n\to n+2$, the masses
$\sum_{C'}g_D(C')/(3\binom{n+2}{2}|\AG(C')|)$ over the parents and $\sum_{X}1/|\AG(X)|$ over the resulting list agree
exactly; for $\cL_{18}$ the mass equals $N(18)/(2\cdot3^{18}\cdot18!)$. The identity was also confirmed for
$D=6,8$ at $18\to20$ and for $D=8$ at $20\to22$.}
\label{tab:chain}
\small
\begin{tabular}{lrrrrl}
\toprule
list & $D$ & parents & $\sum g_D$ & classes & mass $\sum 1/|\AG|$ \\
\midrule
$\cL_{18}$ & --- & --- & --- & 230 & $242424843683204171/282868510998528000$ \\
$\cL_{20}$ & 4 & 230 & $18\,339\,852$ & 2223 & $6912762329362189/52672757760000$ \\
$\cL_{22}$ & 6 & 2223 & $483\,488\,084$ & $194\,664$ & $8942783107/147840$ \\
$\cL_{24}$ & 8 & $194\,664$ & $11\,905\,030\,230$ & $13\,485\,816$ & $939253247414167/209848320$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:class}]
By the above, $\cL_{24}$ represents every class in $\cC_{24}(8)$ exactly once. It has $13\,485\,816$ codes, all
of minimum weight $8$, and $46\,701$ of them have $\scf=1$; by Lemma~\ref{lem:classes} the number of monomial
classes is $2\cdot13\,485\,816-46\,701=26\,924\,931$. This proves (a) and (c). Part (b) is the last row of
Table~\ref{tab:chain} together with Lemma~\ref{lem:classes}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:L22}]
By the above, $\cL_{22}$ represents every class in $\cC_{22}(6)$ exactly once. Exactly $194\,242$ of its codes
have $d=6$, and $11\,470$ of these have $\scf=1$, so there are $2\cdot194\,242-11\,470=377\,014$ monomial classes.
\end{proof}

The value of the mass in Theorem~\ref{thm:class}(b) does not use the list $\cL_{24}$ at all: by~\eqref{eq:mass24}
it follows from the completeness of $\cL_{22}$ and the values $g_8$. By orbit--stabiliser, the number of
self-dual $[24,12,8]$ codes on $24$ labelled coordinates is
\[
|\Gamma_{24}|\cdot\frac{939253247414167}{209848320}
=1\,568\,638\,925\,289\,250\,935\,970\,591\,648\,823\,135\,611\,392\,000,
\]
about $1.5686\cdot10^{42}$, or $4.0002\%$ of all $N(24)\approx3.9214\cdot10^{43}$ self-dual codes of length
$24$. The lower
bound~\eqref{eq:lowerbound} gives at least $\lceil3\cdot939253247414167/209848320\rceil=13\,427\,603$ classes; the
actual number is larger by $58\,213$.

\subsection{The weight enumerators}
Table~\ref{tab:a8} gives the distribution of $A_8$; by~\eqref{eq:gleason} it is the distribution of the weight
enumerators.

\begin{proof}[Proof of Corollary~\ref{cor:A8}]
The values of $A_8$ in Table~\ref{tab:a8} are computed from the stored codes, and they were recomputed for every
code by an independent program (Section~\ref{sec:verify}). They are the $27$ values $9\beta$ of
Corollary~\ref{cor:A8}, which coincide with the values listed in~\cite[Proposition~5.3]{AH23}.
\end{proof}

So the list of known values of $A_8$ was complete. The most frequent value is $A_8=522$ ($4\,446\,371$ classes,
$33.0\%$). The value $A_8=2277$, equivalently $A_{10}=0$, occurs only for $\F_4\otimes\Gol$. Every class with
$A_8\ge954$ has $|\AG(C)|>3$.

\begin{table}[htbp]
\centering
\caption{The $27$ values of $A_8$ among the Hermitian self-dual $[24,12,8]$ codes. For each value: $\beta=A_8/9$;
the number of classes (weak equivalence); the number of these classes with $\scf=1$ and with $|\AG(C)|>3$; the
number of monomial classes $\sum(2-\scf)$; and the exact mass $\sum 1/|\AG(C)|$. The weight enumerator is
determined by $A_8$; for instance $A_{10}=18216-8A_8$ and $A_{12}=156492+28A_8$.}
\label{tab:a8}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r@{\ }lrrrrl}
\toprule
$A_8$ & $(\beta)$ & classes & $\mathrm{sc}=1$ & $|\mathrm{Aut}_\Gamma|>3$ & monomial & mass \\
\midrule
513 & (57) & 951\,871 & 8871 & 11\,304 & 1\,894\,871 & $22886194469/72576$ \\
522 & (58) & 4\,446\,371 & 16\,053 & 28\,491 & 8\,876\,689 & $8509122883/5760$ \\
540 & (60) & 2\,683\,915 & 28 & 10\,110 & 5\,367\,802 & $64290475/72$ \\
549 & (61) & 2\,096\,124 & 11\,762 & 20\,366 & 4\,180\,486 & $200222641/288$ \\
576 & (64) & 1\,901\,498 & 0 & 12\,229 & 3\,802\,996 & $136460189/216$ \\
594 & (66) & 579\,753 & 6490 & 11\,147 & 1\,153\,016 & $6887543/36$ \\
621 & (69) & 237\,562 & 19 & 3056 & 475\,105 & $30204383/384$ \\
630 & (70) & 382\,142 & 0 & 5603 & 764\,284 & $10619345/84$ \\
657 & (73) & 91\,586 & 2578 & 4291 & 180\,594 & $514497677/17280$ \\
684 & (76) & 59\,338 & 0 & 2132 & 118\,676 & $1397503/72$ \\
702 & (78) & 40\,308 & 0 & 1750 & 80\,616 & $9452569/720$ \\
738 & (82) & 7955 & 708 & 1163 & 15\,202 & $12642425/5184$ \\
756 & (84) & 1656 & 4 & 238 & 3308 & $10625/21$ \\
765 & (85) & 3002 & 0 & 403 & 6004 & $801079/864$ \\
792 & (88) & 2068 & 0 & 330 & 4136 & $1018519/1620$ \\
837 & (93) & 442 & 158 & 230 & 726 & $8956777/92160$ \\
846 & (94) & 55 & 0 & 35 & 110 & $1601/144$ \\
864 & (96) & 69 & 0 & 45 & 138 & $331/24$ \\
900 & (100) & 61 & 0 & 42 & 122 & $847/72$ \\
954 & (106) & 26 & 22 & 26 & 30 & $1615/1152$ \\
981 & (109) & 3 & 0 & 3 & 6 & $11/576$ \\
1026 & (114) & 2 & 0 & 2 & 4 & $1/18$ \\
1089 & (121) & 5 & 5 & 5 & 5 & $29/1408$ \\
1197 & (133) & 1 & 0 & 1 & 2 & $1/362880$ \\
1242 & (138) & 1 & 1 & 1 & 1 & $1/17280$ \\
1413 & (157) & 1 & 1 & 1 & 1 & $1/55296$ \\
2277 & (253) & 1 & 1 & 1 & 1 & $1/1468938240$ \\
\midrule
total & & 13\,485\,816 & 46\,701 & 113\,005 & 26\,924\,931 & $939253247414167/209848320$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Automorphism groups}
The order $|\AG(C)|$ takes $45$ values, from $3$ to $6|M_{24}|$ (Table~\ref{tab:aut}). For $13\,372\,811$
classes ($99.16\%$) it is $3$, so the only automorphisms are the scalars; these classes carry $99.59\%$ of the mass.
In the monomial setting, $26\,789\,178$ of the $26\,924\,931$ monomial classes have only the scalars as monomial
automorphisms. There are $106\,744$ classes with $|\AG(C)|=6$ and $996$ classes with $|\AG(C)|\ge24$. The primes
dividing some $|\AG(C)|$ are $2,3,5,7,11$ and $23$; the prime $23$ divides only $|\AG(\F_4\otimes\Gol)|$.
Table~\ref{tab:largest} lists the classes with the largest groups. The second largest group, of order
$362\,880=2^7\cdot3^4\cdot5\cdot7$, belongs to a class with $A_8=1197$ that is not self-conjugate.

\begin{table}[htbp]
\centering
\caption{Distribution of $|\AG(C)|$ (monomial maps and conjugation, including the three scalar maps) over the
$13\,485\,816$ classes: the $45$ values that occur, the number of classes, and in brackets the number of these
with $\scf=1$. A class with $\scf=1$ is one monomial class with $|\AM(C)|=|\AG(C)|/2$; a class with $\scf=0$
consists of two monomial classes ($C$ and $\overline{C}$) with $|\AM|=|\AG|$.}
\label{tab:aut}
\small
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{rr@{\ }l@{\hspace{0.8em}}rr@{\ }l@{\hspace{0.8em}}rr@{\ }l}
\toprule
$|\mathrm{Aut}_\Gamma|$ & \multicolumn{2}{c}{classes ($\mathrm{sc}=1$)} & $|\mathrm{Aut}_\Gamma|$ & \multicolumn{2}{c}{classes ($\mathrm{sc}=1$)} & $|\mathrm{Aut}_\Gamma|$ & \multicolumn{2}{c}{classes ($\mathrm{sc}=1$)} \\
\midrule
3 & 13\,372\,811 & (0) & 120 & 2 & (2) & 1008 & 1 & (0) \\
6 & 106\,744 & (43\,556) & 126 & 1 & (1) & 1152 & 3 & (3) \\
9 & 351 & (0) & 132 & 1 & (1) & 1296 & 1 & (1) \\
12 & 4696 & (2398) & 144 & 17 & (12) & 1440 & 1 & (1) \\
18 & 218 & (72) & 180 & 1 & (0) & 1728 & 1 & (1) \\
24 & 563 & (365) & 192 & 20 & (16) & 2304 & 1 & (1) \\
30 & 1 & (0) & 216 & 1 & (1) & 3024 & 1 & (1) \\
36 & 96 & (52) & 240 & 1 & (1) & 3456 & 2 & (1) \\
42 & 1 & (0) & 288 & 10 & (9) & 8640 & 1 & (1) \\
48 & 142 & (105) & 384 & 8 & (6) & 17\,280 & 1 & (1) \\
54 & 2 & (1) & 432 & 1 & (1) & 18\,432 & 1 & (1) \\
60 & 2 & (2) & 576 & 9 & (7) & 23\,040 & 1 & (1) \\
72 & 27 & (21) & 648 & 2 & (1) & 55\,296 & 1 & (1) \\
96 & 57 & (47) & 768 & 7 & (7) & 362\,880 & 1 & (0) \\
108 & 5 & (1) & 864 & 1 & (1) & 1\,468\,938\,240 & 1 & (1) \\
\midrule
\multicolumn{9}{l}{total: 13\,485\,816 classes (46\,701 with $\mathrm{sc}=1$), 26\,924\,931 monomial classes} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{The classes with the $15$ largest values of $|\AG(C)|$ ($18$ classes). A code identifier
\texttt{c}$xxxx$\texttt{l}$yyyyyy$ refers to line $yyyyyy$ (counted from $0$) of file $xxxx$ of the list; the separator \texttt{l} is the lower-case letter~l. $W=10$ marks the class
\code{c0359l000015}, one of the two classes whose weight-$8$ words span only a subcode of dimension~$11$
(Section~\ref{sec:special}). The largest order is $6|M_{24}|=2^{11}\cdot 3^{4}\cdot 5\cdot 7\cdot 11\cdot 23$. Names
are those of the cited papers; $^{*}$\,identified through an exhaustive search of double circulant codes (see
Table~\ref{tab:published}).}
\label{tab:largest}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlrc>{\raggedright\arraybackslash}p{6.2cm}}
\toprule
$|\mathrm{Aut}_\Gamma|$ & code id & $A_8$ & $\mathrm{sc}$ & identification \\
\midrule
1\,468\,938\,240 & \texttt{c0678l005305} & 2277 & 1 & $\mathbb{F}_4\otimes\mathcal{G}_{24}$ $=$ $C'_{24,2}$ \cite{Rob21} $=$ extended QR code \cite{DL24}; double circulant \cite{Gul00}$^{*}$ \\
362\,880 & \texttt{c0678l005306} & 1197 & 0 &  \\
55\,296 & \texttt{c0359l000016} & 1413 & 1 & $C'_{24,8}$ \cite{Rob21} \\
23\,040 & \texttt{c0678l005307} & 837 & 1 &  \\
18\,432 & \texttt{c0359l000015} & 837 & 1 & $W=10$; $C'_{24,12}$ \cite{Rob21} $=$ $C_{24,1,7}$ \cite{Har24} \\
17\,280 & \texttt{c0777l003098} & 1242 & 1 &  \\
8640 & \texttt{c0359l000042} & 657 & 1 &  \\
3456 & \texttt{c0678l004939} & 1089 & 1 &  \\
 & \texttt{c0678l005308} & 765 & 0 &  \\
3024 & \texttt{c0362l000000} & 513 & 1 & $C_{24,\omega,9}$ \cite{Har24} \\
2304 & \texttt{c0041l003808} & 837 & 1 &  \\
1728 & \texttt{c0678l000478} & 1089 & 1 & $C'_{24,4}$ \cite{Rob21} \\
1440 & \texttt{c0359l000040} & 837 & 1 &  \\
1296 & \texttt{c0006l066036} & 513 & 1 &  \\
1152 & \texttt{c0546l029358} & 837 & 1 & $C_{24,1,6}$ \cite{Har24} \\
 & \texttt{c0678l004944} & 513 & 1 &  \\
 & \texttt{c0681l007066} & 549 & 1 &  \\
1008 & \texttt{c0038l077769} & 513 & 0 &  \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Special codes}\label{sec:special}
The class of $\F_4\otimes\Gol$ is \code{c0678l005305}; its stored $|\AG|$, $A_8$ and $\scf$ agree with
Proposition~\ref{prop:golay}, and the order was also recomputed independently (Section~\ref{sec:verify}). It is
the class of Roberts' code $C'_{24,2}$~\cite{Rob21} and of the extended quadratic residue code of
length~$24$~\cite{DL24}; this identification is our computation. It is also the class of the double circulant
code with $A_8=2277$ that an exhaustive search of double circulant codes finds; \cite[p.~24]{AH23} credits this
value of $A_8$ to the double circulant codes of~\cite{Gul00}.

For all but two classes the codewords of weight~$8$ span the code. In the two exceptions they span a subcode of
dimension $11$, and the words of weight at most $10$ span the code: \code{c0041l003819} ($A_8=513$,
$|\AG|=576$, $\scf=1$), which is not among the published codes that we rebuilt (Section~\ref{sec:literature}),
and \code{c0359l000015} ($A_8=837$,
$|\AG|=18\,432$, $\scf=1$), which is Harada's code $C_{24,1,7}$~\cite{Har24} and Roberts' code
$C'_{24,12}$~\cite{Rob21}. Both were confirmed by enumerating all $4^{12}$ codewords.

\subsection{Self-conjugacy}
Exactly $46\,701$ classes ($0.35\%$) are self-conjugate; each of the other $13\,439\,115$ classes consists of two
monomial classes. A self-conjugate class has $|\AG|=2|\AM|$ divisible by $6$, so none of the classes with
$|\AG|=3$ is self-conjugate. For twelve values of $A_8$ (namely $576$, $630$, $684$, $702$, $765$, $792$, $846$,
$864$, $900$, $981$, $1026$, $1197$) there is no self-conjugate class, while all five classes with $A_8=1089$ are
self-conjugate. For comparison, all codes of length at most $16$ are self-conjugate~\cite{HLMT10}.

\subsection{Codes in the literature}\label{sec:literature}
We rebuilt the $[24,12,8]$ codes for which we found explicit constructions in arXiv
sources~\cite{Rob21,Har24,AH23,DL24} and added $\F_4\otimes\Gol$. Araya and Harada~\cite[p.~24]{AH23} credit the
values $A_8=522$, $594$, $1089$ and $2277$ to the double circulant codes of~\cite{Gul00}; we did not have access
to~\cite{Gul00} and represented these codes by the four classes that an exhaustive search of double circulant codes
finds. This gives $53$ classes (Table~\ref{tab:published}). Each of them was found in the list exactly once, with
the same $|\AG|$, $d$, $A_8$ and $\scf$. Roberts~\cite{Rob21} reports $347$ codes but gives explicit data for $35$,
which are included. We have not compared the list with the journal-only sources~\cite{CP83,Kim01,RY98,Rus02},
which were not accessible to us. For such a comparison we note that, by Table~\ref{tab:aut}, exactly $13$, $6$,
$2$ and $1$ classes ($16$, $9$, $2$ and $1$ monomial classes) have an automorphism of order $5$, $7$, $11$ and
$23$, respectively, and that $|\AG(C)|$ is divisible by~$9$, a necessary condition for a non-scalar automorphism of
order~$3$, for $760$ classes ($1325$ monomial classes).

\begin{table}[htbp]
\centering
\caption{Hermitian self-dual $[24,12,8]$ codes rebuilt from the literature and located in the list.
``Matrices'' is the number of generator matrices rebuilt from the source, ``classes'' the number of distinct
classes among them. In all there are $53$ distinct classes.}
\label{tab:published}
\small
\begin{tabular}{l>{\raggedright\arraybackslash}p{6.0cm}rr}
\toprule
source & codes & matrices & classes \\
\midrule
\cite{Rob21}, Table~2 & $C'_{24,i}$, $i=1,\dots,20$ & 20 & 20 \\
\cite{Rob21}, Table~4 & Gray images of the codes $C'_{12,i}$ over $\F_4+u\F_4$, $i=1,\dots,15$ & 15 & 15 \\
\cite{Har24}, Table~2 & $C_{24,1,i}$ ($7$), $C_{24,\omega,i}$, $C_{24,\overline{\omega},i}$ ($9+9$) & 25 & 16 \\
\cite{AH23}, Section~5.1 & $C_{24,4}$, $N_{24,1}$, $N_{24,2}$ & 3 & 3 \\
\cite{DL24} & extended quadratic residue code & 1 & 1 \\
--- & $\mathbb{F}_4\otimes\mathcal{G}_{24}$ (Proposition~\ref{prop:golay}) & 1 & 1 \\
\cite{Gul00}$^{*}$ & double circulant codes, $A_8\in\{522,594,1089,2277\}$ & 5 & 4 \\
\midrule
all & & 70 & 53 \\
\bottomrule
\end{tabular}

\smallskip
\parbox{0.92\linewidth}{\footnotesize $^{*}$\,Not transcribed: the four classes are those that an exhaustive
search of double circulant codes finds; \cite[p.~24]{AH23} credits these four values of $A_8$ to~\cite{Gul00}.}
\end{table}

\subsection{Lengths up to 22}\label{sec:small}
Table~\ref{tab:small} compares our lists at lengths up to $22$ (and, at length $20$ with $d=2$, the codes derived
from $\cL_{18}$) with the published classifications, which count monomial classes; the conversion uses
Lemma~\ref{lem:classes}. All published
numbers are reproduced, including the numbers of conjugate pairs given in~\cite[p.~13]{HLMT10} and~\cite[Sections~3.3 and~4]{HM11},
and at lengths $18$, $20$ and for the extremal codes of length $22$ also the multisets of automorphism group
orders of~\cite[Table~3]{HLMT10} and~\cite[Tables~2 and~3]{HM11}. The masses of the codes of length $22$ with $d=6$
and $d=8$ are $68901131863/1140480$ and $602364737/7983360$. The largest automorphism group of a $[22,11,6]$ code
has order $|\AG|=5\,322\,240$, and $87.9\%$ of these classes have $|\AG|=3$.

\begin{table}[htbp]
\centering
\caption{Hermitian self-dual codes of lengths $n\le 22$: the counts of our computation against the published
counts, which are up to monomial equivalence. Columns: the number of classes (weak equivalence); the number of
these with $\scf=0$, each of which is a pair $\{C,\overline{C}\}$ of monomial classes; the number of monomial
classes $\sum(2-\scf)$; the published number. ``aut'' marks the rows where the multiset of the orders
$|\AM(C)|$ also agrees with the published table. For $n=2,4,\dots,14$ there are $1,1,2,3,5,10,21$ classes, as
in~\cite{MOSW78}. At $n\le16$ every class is self-conjugate, and the numbers of classes with $d=2,4,6$ also agree
with \cite[Table~1]{HM11}. The row $n=20$, $d=2$ is derived from $\cL_{18}$:
by~\cite[Theorem~28]{MOSW78} (see~\cite[Section~3.1]{HM11}) these codes are the direct sums of the code $i_2$ of
length~$2$ with the codes of length~$18$, and their orders follow from $|\AM(i_2\oplus C)|=6(k+1)|\AM(C)|$,
where $k$ is the number of summands $i_2$ of~$C$. For $n=22$, $d=6$ we know of no published count.}
\label{tab:small}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlrrrrl}
\toprule
$n$ & $d$ & classes & $\mathrm{sc}=0$ & monomial & published & source \\
\midrule
16 & all & 55 & 0 & 55 & 55 & \cite{CPS79} \\
\midrule
18 & 2 & 55 & 0 & 55 & 55 & \cite{HLMT10}, aut \\
 & 4 & 146 & 13 & 159 & 159 & \cite{HLMT10}, aut \\
 & 6 & 28 & 2 & 30 & 30 & \cite{HLMT10}, aut \\
 & 8 & 1 & 0 & 1 & 1 & \cite{HLMT10}, aut \\
 & all & 230 & 15 & 245 & 245 & \cite{HLMT10} \\
\midrule
20 & 2 & 230 & 15 & 245 & 245 & \cite{HM11}, aut \\
 & 4 & 1545 & 636 & 2181 & 2181 & \cite{HM11}, aut \\
 & 6 & 676 & 323 & 999 & 999 & \cite{HM11}, aut \\
 & 8 & 2 & 0 & 2 & 2 & \cite{HM11}, aut \\
 & all & 2453 & 974 & 3427 & 3427 & \cite{HM11} \\
\midrule
22 & 6 & 194\,242 & 182\,772 & 377\,014 & --- & --- \\
 & 8 & 422 & 301 & 723 & 723 & \cite{HM11}, aut \\
\bottomrule
\end{tabular}
\end{table}

The extremal codes of length $22$ also give a short proof of the theorem of Lam and Pless that does not use
Assumption~(A).

\begin{proposition}\label{prop:covering}
\textup{(a)} Every Hermitian self-dual $[22,11,8]$ code has covering radius $6$.
\textup{(b)} There is no Hermitian self-dual $[24,12,10]$ code.
\end{proposition}

\begin{proof}
(a) By~\cite[Section~4]{HM11} there are exactly $422$ classes of self-dual $[22,11,8]$ codes. The $422$ codes with
$d=8$ in $\cL_{22}$ are self-dual with $d=8$ and have pairwise distinct coset weight distributions, as computed by
an independent program (Harada and Munemasa report the same distinctness for their codes); since the coset
weight distribution is invariant under $\Gamma_{22}$, these codes represent all $422$ classes. For each of them, a
breadth-first computation over all $4^{11}$ cosets shows that every coset contains a vector of weight at most $6$
and that some coset has minimum weight exactly $6$.
(b) Let $X$ be a self-dual $[24,12,\ge10]$ code and choose a pair $P$ and an isotropic line $\ell$. By
Lemma~\ref{lem:reduction}, $C'=X_{P,\ell}$ is a self-dual $[22,11,\ge8]$ code, hence of minimum weight $8$ by the
bound $d\le2\lfloor 22/6\rfloor+2$, and $X^P$ is a $10$-good hyperplane of $C'$. By
Proposition~\ref{prop:criterion}(iii), some coset of $C'$ would have minimum weight at least $8$, contradicting~(a).
\end{proof}

This argument uses the classification of~\cite{HM11}, Lemma~\ref{lem:reduction}, Proposition~\ref{prop:criterion}
and a computation of about $90$ seconds. It takes its $422$ representatives from $\cL_{22}$ but checks them
independently, so it depends neither on Theorem~\ref{thm:class} nor on the correctness of our classification
program. The program's counting mode, run with $D=10$, also gives $g_{10}=0$ for all $422$ codes.

\section{Verification of the classification}\label{sec:verify}

Table~\ref{tab:verify} summarises the checks of the final list; ``indep.'' says whether a check is independent of
the classification program, that is, shares no code with it (the footnotes qualify this). We describe what was verified, what was tested, and what remains assumed.

\begin{table}[htbp]
\centering
\caption{Checks of the list $\cL_{24}$. The first block establishes properties of every code; the second block
tests the parts of Assumption~(A) used in the last step; the third block consists of further consistency
checks.}
\label{tab:verify}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{5.5cm}c>{\raggedright\arraybackslash}p{2.4cm}}
\toprule
check & method and scope & indep. & result \\
\midrule
exact mass of the list & $\sum 1/|\AG|$ over all $13\,485\,816$ codes, exact rational arithmetic, several
separate implementations & yes & $=$ \eqref{eq:mass24} \\
mass from the parents & right-hand side of \eqref{eq:mass24} over the $194\,664$ parents ($\sum
g_8=11\,905\,030\,230$) & no$^{a}$ & Table~\ref{tab:chain} \\
validity of every code & reduced echelon form, rank $12$, Hermitian orthogonality of all $78$ pairs of rows &
yes & $0$ failures \\
$d$, $A_8$, $W$ of every code & program written from scratch (two information sets, all words of weight $\le
8$) & yes & $0$ mismatches \\
the two $W=10$ codes & enumeration of all $4^{12}$ codewords, three implementations & yes & confirmed \\
distinct canonical forms & digests of all $13\,485\,816$ stored matrices & yes & all distinct \\
\midrule
(A1), canonical forms & $26\,346$ random $\Gamma_{24}$-images of $6458$ codes, re-canonicalised; about $60\,000$
images of about $15\,000$ codes in all & no$^{b}$ & $0$ mismatches \\
(A2), $|\AG|$ and $\scf$ & group computation without nauty, $2050$ codes including all $996$ with
$|\AG|\ge 24$ & yes & all agree \\
(A3), $g_8$ of the parents & recount by an independent program, every $50$th parent ($3894$ parents) & yes &
$0$ differences \\
\midrule
run against count & good hyperplanes per parent, all $194\,664$ parents & no$^{a}$ & $0$ differences \\
uniform sample & $100$ uniformly random $[24,12,8]$ codes looked up & yes$^{c}$ & $100/100$ found \\
published codes & $53$ classes from the literature (Table~\ref{tab:published}) & yes$^{d}$ & $53/53$ \\
Monte Carlo & $10^7$ uniformly random self-dual codes, $398\,849$ with $d=8$ & yes & $-0.3\%$ from \eqref{eq:mass24}
($1.9\sigma$) \\
weight enumerators & all $4^{12}$ codewords of $51$ codes (every value of $A_8$) & yes & as
in~\eqref{eq:gleason} \\
\bottomrule
\end{tabular}

\smallskip
\parbox{0.95\linewidth}{\footnotesize
$^{a}$\,Same program as the classification, different mode.
$^{b}$\,The random transformations are generated independently of the program, but the canonical forms are the
program's. $^{c}$\,The sampler is independent of the program; the look-up uses the program's canonical form.
$^{d}$\,Rebuilt and checked independently; located with the program's canonical form.}
\end{table}

\subsection{Verified properties}
The first block of Table~\ref{tab:verify} concerns all $13\,485\,816$ stored matrices. The validity
check (reduced echelon form with $12$ nonzero rows; Hermitian orthogonality of all $78$ pairs of rows, including
each row with itself) has two implementations, and the C program that recomputed $d$, $A_8$ and $W$ from two
disjoint information sets was validated against full enumeration on $1255$ codes, including synthetic codes with
$d=2,4,6,8$. For the parent lists, the rank, the self-orthogonality and the minimum weight of all codes of
$\cL_{18}$, $\cL_{20}$ and $\cL_{22}$ were recomputed by independent programs, and the stored canonical forms of
each list are pairwise distinct. The $51$ fully enumerated codes are one for each value of $A_8$, both codes with
$W=10$, the seven largest groups and $20$ random codes (these sets overlap); for every weight $w$, each coordinate lies in the support
of exactly $wA_w/24$ codewords of weight $w$, in accordance with the $1$-design property used in~\cite{AH23}.

\subsection{Tests of Assumption~(A)}\label{sec:tests}
\emph{Canonical forms.} The random elements of $\Gamma_{24}$ of Table~\ref{tab:verify} (random permutation,
scalars and change of basis, conjugation with probability $1/2$) were applied to codes including every class with
$|\AG|\ge24$, and part of them were generated by a second, independent program; moreover, $714$ randomly
transformed codes were looked up in the whole list and found exactly once, at their original positions.

\emph{Automorphism groups.} For $2050$ codes of the list, including all $996$ classes with $|\AG|\ge24$ and $806$ codes
with $|\AG|=3$, the order $|\AG(C)|$ and the flag $\scf(C)$ were recomputed without nauty or any other graph
isomorphism software: the coordinate permutations preserving the set of supports of the weight-$8$ words are found by
backtracking, and for each of them the compatible scalings are counted; for the six largest groups the order is
computed by orbit--stabiliser along a base. All values agree with the stored ones, as did the values of the $1817$ codes
tested in the same way during the computation. On every code, $3$ divides $|\AG|$, and $6$ divides $|\AG|$ when $\scf=1$. The classes
with $|\AG|=3$, which were sampled as stated, carry $99.59\%$ of the mass; a wrong order among them would change
the mass of the list unless other errors compensated it exactly.

\emph{Good hyperplanes.} An independent program recomputed, parent by parent, $g_4$, $g_6$ and $g_8$ for all codes
of $\cL_{18}$ ($\sum g_4=18\,339\,852$), $g_6$ and $g_8$ for all codes of $\cL_{20}$ ($\sum g_6=483\,488\,084$), and
$g_8$ for every $50$th code of $\cL_{22}$ ($3894$ parents, $\sum g_8=236\,711\,174$); every value agrees with the
classification program. The
numbers of good hyperplanes counted by the main run agree with the separately computed values $g_8$ for all
$194\,664$ parents; this is a consistency check only, since both come from the same program.

\emph{Parents.} Every code of $\cL_{18}$, $\cL_{20}$ and $\cL_{22}$ was mapped by random elements of $\Gamma_n$,
generated by a program independent of the classification program ($5$, $3$ and $1$ images per code,
respectively), and the images were re-canonicalised by the classification program (with nauty for $\cL_{18}$): in
every case the stored canonical form, $|\AG|$, $d$ and $\scf$ were recovered. Recomputed with Traces, the canonical
forms of $\cL_{18}$ are again pairwise distinct and the orders are unchanged. The automorphism group orders of the
parent lists were not recomputed by a program independent of nauty and Traces. They enter the exact identities of
Table~\ref{tab:chain}, and at lengths $18$, $20$ and for $d=8$ at length $22$ their distributions agree with the
published tables (Section~\ref{sec:small}).

\subsection{Tests independent of the mass identity}\label{sec:sampling}
A sampler independent of the classification program, based on random isotropic flags, produced $100$ uniformly random
$[24,12,8]$ codes; each was found in the list exactly once, with matching stored data. If a fraction $f$ of the labelled
codes were missing, this would happen with probability $(1-f)^{100}$. Among $10^7$ uniformly random self-dual codes of
length $24$, $398\,849$ have $d=8$, a fraction $0.039885\pm0.000062$, against the value $0.0400024$ implied
by~\eqref{eq:mass24}; the difference is $1.9$ standard deviations. All $53$ published classes were found
(Section~\ref{sec:literature}), and the lists at lower lengths reproduce all published counts (Table~\ref{tab:small}).

\subsection{What is assumed}\label{sec:assumed}
Assumption~(A) is tested but not proved. If (A1) failed for some class, that class could appear twice in the list,
and with the mass fixed a missing class with the same $|\AG|$ would compensate; if (A2) failed, wrong orders could
compensate each other. Both would have to happen exactly enough to preserve the rational identity
of Table~\ref{tab:chain}. The mass identity does not test the counts $g_D$ themselves: they are computed by the
routine that also enumerates the candidates, and an error of that routine that depended only on the class of the
extended code would remove the same classes from both sides of (H5). This is why the counts are part of
Assumption~(A); the recounts of Section~\ref{sec:tests} test them, and the sampling tests of
Section~\ref{sec:sampling} do not depend on them. The values $g_8$ of $49/50$ of the parents come only from the
classification program, in two modes; a full independent recount would take about nine CPU hours. Lastly, the
classification and the checks of this section were done on one machine (the list $\cL_{24}$ was later computed again
from $\cL_{22}$ on a second system, with the same program and the same result, see Section~\ref{sec:run}; this is a
repetition, not an independent implementation), and there are no formal proofs of the programs.

\section{The search}\label{sec:search}

Let $\cL_{24}$ be the list of Section~\ref{sec:complete}; under Assumption~(A) it contains exactly one code from
each class in $\cC_{24}(8)$ (Section~\ref{sec:proof}). We call a pair $(E^*,G)$ of a code
$E^*\in\cL_{24}$ and a Golay code $G$ on the coordinates $\{1,\dots,24\}$ of $E^*$ a \emph{solution} if it satisfies
conditions (i)--(iii) of Theorem~\ref{thm:app}. By that theorem, Theorem~\ref{thm:main} holds if there is no
solution. This section describes the search for solutions, the program, the computation and its checks.

\subsection{Golay codes with a given octad}\label{sec:frame}
A \emph{placement} is a permutation $\pi$ of $\{1,\dots,24\}$; it gives the Golay code $\pi(\Gol)$. Every Golay
code on $\{1,\dots,24\}$ arises in this way, and two placements $\pi,\pi'$ give the same code if and only if
$\pi^{-1}\pi'\in M_{24}=\mathrm{Aut}(\Gol)$; hence there are $24!/|M_{24}|$ Golay codes on $\{1,\dots,24\}$. We use
the following classical facts about $\Gol$. Its octads form a Steiner system $S(5,8,24)$, and $M_{24}$ is transitive
on the $759$ octads. The stabiliser in $M_{24}$ of an octad $O_0$ has order $|M_{24}|/759=322\,560$ and induces the
alternating group $A_8$ on $O_0$; the kernel of this action has order $16$ and acts regularly on the $16$ points
outside $O_0$.
(The order of $M_{24}$ and the count $24!/|M_{24}|=969\cdot2\cdot15!$ below were recomputed for the labelled reference
code of the program.) Fix an octad $O_0$ of $\Gol$ and a point $q_0\notin O_0$.

\begin{lemma}\label{lem:frame}
Let $T$ be a $5$-subset and $O$ an $8$-subset of $\{1,\dots,24\}$.
\begin{enumerate}
\item[(a)] Every Golay code on $\{1,\dots,24\}$ has exactly one octad that contains $T$.
\item[(b)] Let $\beta_+,\beta_-:O_0\to O$ be bijections such that $\beta_-^{-1}\beta_+$ is an odd permutation of $O_0$,
and let $c\in\{1,\dots,24\}\setminus O$. Every Golay code that has $O$ as an octad is equal to $\pi(\Gol)$ for exactly
one placement $\pi$ whose restriction to $O_0$ is $\beta_+$ or $\beta_-$ and which satisfies $\pi(q_0)=c$. In particular
there are $2\cdot15!$ Golay codes with the octad $O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The octads of a Golay code form a Steiner system $S(5,8,24)$. (b) Let $H$ be the stabiliser of $O_0$ in $M_{24}$
and $K$ the kernel of its action on $O_0$. If $\pi(\Gol)$ has the octad $O$, then $\pi^{-1}(O)$ is an octad of $\Gol$;
since $M_{24}$ is transitive on the octads, the code is also given by a placement with $\pi(O_0)=O$. Two placements
$\pi,\pi'$ with $\pi(O_0)=\pi'(O_0)=O$ give the same code if and only if $\pi'=\pi h$ with $h\in H$. The restrictions to
$O_0$ of the placements $\pi h$, $h\in H$, are the bijections $\pi|_{O_0}\circ\alpha$ with $\alpha\in A_8$. Exactly one
of $\beta_+,\beta_-$ is among them, and the placements $\pi h$ with this restriction form a coset $\pi h_0K$. Since
$K$ acts regularly on the points outside $O_0$, exactly one of them maps $q_0$ to $c$. Finally, for each of the two
bijections there are $15!$ placements with the given restriction to $O_0\cup\{q_0\}$, and by the uniqueness just shown
they give pairwise different codes.
\end{proof}

Summing over the $\binom{19}{3}=969$ sets $O\supseteq T$ gives $969\cdot2\cdot15!=2\,534\,272\,925\,184\,000=24!/|M_{24}|$,
in accordance with~(a).

\subsection{The search for one code}\label{sec:onecode}
Let $E^*\in\cL_{24}$, and let $\mathcal S_8$, $\mathcal S_{10}$ and $\mathcal S_{12}$ be the sets of its weight-$8$,
weight-$10$ and weight-$12$ supports. We call an $8$-set $O$ \emph{allowed} if $|O\cap s|\le6$ for all $s\in\mathcal S_8$
and $O\not\subseteq s$ for all $s\in\mathcal S_{10}$, and a $12$-set allowed if it does not belong to $\mathcal S_{12}$.
Thus $(E^*,G)$ is a solution if and only if all octads and all dodecads of $G$ are allowed. For a $5$-set $T$ let
$a(T)$ be the number of allowed $8$-sets that contain $T$. By Lemma~\ref{lem:frame}(a), for every $T$, each solution
$(E^*,G)$ has exactly one octad of $G$ containing $T$, and this octad is allowed. The search for $E^*$ has three steps.
\begin{enumerate}
\item[(1)] The program enumerates the $4^{12}$ codewords of $E^*$, checks that the numbers of codewords of each
weight are those given by~\eqref{eq:gleason} for the value of $A_8$ stored in the list, and collects $\mathcal S_8$,
$\mathcal S_{10}$ and $\mathcal S_{12}$.
\item[(2)] It computes $a(T)$ for all $\binom{24}{5}=42\,504$ sets $T$ and chooses a set $T$ for which $a(T)$ is
smallest.
\item[(3)] For each allowed $8$-set $O\supseteq T$ it chooses $\beta_+$, $\beta_-$ and $c$ as in
Lemma~\ref{lem:frame}(b) and searches, for each of the two bijections, the $15!$ placements of the lemma by a
depth-first search, in which the $15$ points outside $O_0\cup\{q_0\}$ receive their images one after the other.
\end{enumerate}
A partial placement is abandoned in three situations: an octad or a dodecad $x$ of $\Gol$ has all its points placed
and its image is not allowed; all points of $x$ but one are placed, in which case the images of the last point that
would make the image of $x$ not allowed are removed from its set of possible images; or some point that is not yet
placed has no possible image left, or some coordinate that is not yet used is a possible image of no such point.
Each of these rules removes only partial placements that cannot be completed to a placement all of whose octads and
dodecads have allowed images. Hence the search finds every solution $(E^*,G)$, and by Lemma~\ref{lem:frame} it finds
each of them exactly once, whatever the choices of $T$, $\beta_\pm$ and $c$ are. The program chooses $\beta_\pm$ and
$c$ so as to keep the branching small. A \emph{search node} is a partial placement visited in step~(3); the number of
nodes of a search does not depend on the machine.

Two codes of the list are special. For the code \code{c0678l005306} of Table~\ref{tab:largest} the chosen set $T$ has
$a(T)=0$, so that step~(3) is empty and there is no solution. For $\F_4\otimes\Gol$ every $5$-set has $a(T)=840$; its
search is by far the longest, and we divided it into $20$ parts, part~$r$ consisting of the allowed $8$-sets
$O\supseteq T$ whose index is congruent to $r$ modulo~$20$.

\subsection{The program and its tests}\label{sec:searchtests}
The search program is written in~C. No code of the list was expected to have a solution, so that tests with
solutions need constructed instances. In a \emph{planted instance}, Golay codes $G_1,\dots,G_k$ are chosen for a code
$E^*$, and exactly those supports are deleted from $\mathcal S_8$, $\mathcal S_{10}$ and $\mathcal S_{12}$ that violate
(i)--(iii) for some $G_j$; the codes $G_j$ are then solutions of the modified instance. We made the following tests.
\begin{enumerate}
\item[(a)] \emph{Three programs.} On a planted instance with six planted codes, the search program, a second search
program and a third, straightforward program each found exactly the planted codes, each of them once. The third
program was written independently, from the definitions, with its own construction of the Golay code and its own
enumeration of the supports. The second search program is a variant of the first: the two share the enumeration of
the supports, the tables of the sets that are not allowed and the rules by which partial placements are abandoned,
and they differ in the way the symmetry under $M_{24}$ is removed (conditions on the order of the images, instead of
Lemma~\ref{lem:frame}). On a planted instance with five planted codes and on eight smaller planted instances the two
search programs found exactly the planted codes.
\item[(b)] \emph{Relabelling.} On planted instances and on instances with further supports deleted, the number of
solutions is the same after random permutations of the coordinates of $E^*$.
\item[(c)] \emph{Length $48$.} The analogous search at length~$48$ returns only the extended quadratic residue code.
\item[(d)] \emph{Real codes.} For $150$ Hermitian self-dual $[24,12,8]$ codes, the two search programs both completed
the search without finding a solution, and the supports collected in step~(1) agreed with an independent enumeration.
For $44$ codes of the list, the weight distribution, the numbers of supports and the values $a(T)$ of all $5$-sets were
recomputed independently.
\item[(e)] \emph{Parts.} When a search is divided into parts as for $\F_4\otimes\Gol$, the numbers of nodes and of
solutions of the parts add up to those of the undivided search.
\item[(f)] \emph{Compilers.} The program gives the same output, apart from the times, with two compilers at two
optimisation levels.
\item[(g)] \emph{Faulty variants.} Variants of the program with deliberately introduced errors are detected by the
known-answer tests of Section~\ref{sec:runchecks}.
\end{enumerate}
These tests support the correctness of the program, but they do not prove it.

\subsection{The computation}\label{sec:run}
The search was run on 2 and 3 December 2026 on the MeluXina cluster (LuxProvide, Luxembourg), on nodes with $128$
cores of type AMD EPYC 7H12. The list $\cL_{24}$ was first computed again on the cluster, from the stored list
$\cL_{22}$, by the classification program of Section~\ref{sec:impl}, compiled there with another compiler version than
for the computation of Section~\ref{sec:impl}; the lists of the parents and the numbers $g_8$ were not recomputed. 
The
contents of the $779$ files of the new list have the same SHA-256 digests as those of the original list,
 so that the two lists are identical; the checks of the first block of
Table~\ref{tab:verify} that are part of the software distributed with the search (validity and minimum weight of every
code by an independent program, distinctness of the canonical forms, and the exact mass) were repeated on the new
list and passed. This repetition reproduces the classification on other hardware with the same programs; it is not
an independent classification.

The list was divided into $28\,648$ batches: $28\,647$ batches of $372$ to $499$ codes, and one batch that consists of
$\F_4\otimes\Gol$ alone, whose search was divided into the $20$ parts of Section~\ref{sec:onecode}. The batches ran on
$55$ nodes of the cluster. In total the search visited
\[
334\,736\,570\,697\,617\approx3.35\cdot10^{14}
\]
search nodes and took $64\,157$ CPU hours, on average $2.5\cdot10^7$ nodes and $17$ seconds per code. \textbf{No
solution was found.} Table~\ref{tab:nodes} gives the numbers of nodes by the value of $A_8$.

\begin{table}[t]
\caption{The search by the value of $A_8$: number of codes, and mean and maximum number of search nodes per code
(in millions). For $A_8=1197$ the search is empty (Section~\ref{sec:onecode}).}
\label{tab:nodes}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rrrr@{\qquad\quad}rrrr}
\toprule
$A_8$ & codes & mean & max & $A_8$ & codes & mean & max \\
\midrule
513 & $951\,871$ & 23.07 & 25.83 & 792 & $2\,068$ & 41.85 & 46.61 \\
522 & $4\,446\,371$ & 23.50 & 25.87 & 837 & $442$ & 46.13 & 52.03 \\
540 & $2\,683\,915$ & 24.39 & 26.82 & 846 & $55$ & 45.80 & 51.72 \\
549 & $2\,096\,124$ & 24.85 & 28.14 & 864 & $69$ & 48.57 & 53.70 \\
576 & $1\,901\,498$ & 26.29 & 28.88 & 900 & $61$ & 52.50 & 59.70 \\
594 & $579\,753$ & 27.30 & 30.70 & 954 & $26$ & 59.16 & 70.82 \\
621 & $237\,562$ & 28.89 & 31.80 & 981 & $3$ & 51.41 & 62.52 \\
630 & $382\,142$ & 29.45 & 32.56 & 1026 & $2$ & 72.52 & 83.32 \\
657 & $91\,586$ & 31.19 & 34.57 & 1089 & $5$ & 68.10 & 91.90 \\
684 & $59\,338$ & 33.01 & 36.28 & 1197 & $1$ & 0.00 & 0.00 \\
702 & $40\,308$ & 34.34 & 38.39 & 1242 & $1$ & 128.87 & 128.87 \\
738 & $7\,955$ & 37.19 & 42.17 & 1413 & $1$ & 223.18 & 223.18 \\
756 & $1\,656$ & 38.36 & 43.41 & 2277 & $1$ & 1489.45 & 1489.45 \\
765 & $3\,002$ & 39.19 & 43.82 &  & & &  \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Checks of the computation}\label{sec:runchecks}
The computation was organised so that a separate verification program can check it from its records. Every search
produces a record with its result, the numbers of nodes at each depth, the set $T$, the number $a(T)$, the SHA-256
digest of the line of the list that was searched, and the SHA-256 digest of the program binary.
\begin{enumerate}
\item[(a)] \emph{Known-answer tests.} Twelve test instances with known output are part of the software: eight planted
instances, two codes without solutions, a planted instance run as one part of a divided search, and a planted
instance run exactly as in the computation. Before each batch, and before each of the $20$ parts, the program was
run on one of them, in rotation, and before each part also on the divided instance. In all $28\,687$ runs the
number of solutions, the solutions themselves and the numbers of nodes at each depth were equal to the stored
values.
\item[(b)] \emph{The binary.} All records come from one binary of the search program. Before the computation this
binary was run on the cluster on two larger planted instances, with $5$ and $6$ planted codes and $8.8\cdot10^7$ and
$1.4\cdot10^8$ nodes, on three of the instances of~(a) and on the short version of a set of regression tests, with the expected
results.
\item[(c)] \emph{Coverage.} The verification program read the list again, recomputed its digest and its mass, checked
that the batches consist of exactly the lines of the list, and checked from the digests in the records that every
line was searched completely and exactly once: $13\,485\,815$ codes by one search each and $\F_4\otimes\Gol$ by $20$
parts that cover its $840$ allowed $8$-sets exactly once. It also checked invariants of every record, for example
that the number of nodes is the sum of the numbers at the individual depths and that the first level of an undivided
search has $30\,a(T)$ nodes, fifteen for each allowed $8$-set and each of the two bijections of
Lemma~\ref{lem:frame}(b).
\item[(d)] \emph{The special codes.} For \code{c0678l005306}, a program independent of the search program confirmed
that $a(T)=0$ for the set $T$ of the record, and for $\F_4\otimes\Gol$ it confirmed $a(T)=840$.
\item[(e)] \emph{Second program.} The second search program of Section~\ref{sec:searchtests} repeated the search for
$13\,462$ codes, a pseudo-random sample of one code in a thousand that was fixed before the computation. It also
found no solution. Since the two search programs share their core routines (Section~\ref{sec:searchtests}(a)), this
repetition tests the symmetry reduction and the execution of the runs, not the shared routines.
\end{enumerate}
The verification program wrote a certificate that lists the SHA-256 digests of all files on which it rests. No run
of the computation failed or had to be repeated. The search for the codes outside the sample of~(e) has not been
repeated.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

\begin{assumptionS}
\textup{(S1)} The search program is correct: run on a code $E^*$ of $\cL_{24}$, it reports a solution whenever some Golay
code $G$ on the coordinates of $E^*$ satisfies \textup{(i)--(iii)}; when the search for a code is divided into parts, as
for $\F_4\otimes\Gol$, some part reports a solution.
\textup{(S2)} The runs of the program on the codes of $\cL_{24}$ were executed correctly, and their recorded outputs
are complete.
\end{assumptionS}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:app}, and since under Assumption~(A) the list $\cL_{24}$ contains exactly one code from each class
in $\cC_{24}(8)$ (Section~\ref{sec:proof}), a binary doubly-even self-dual $[72,36,16]$ code with an automorphism of
order~$3$ exists if and only if (i)--(iii) hold for some code $E^*$ of $\cL_{24}$ and some Golay code $G$ on its
coordinates. By (S1) the search program would report a solution for this
$E^*$, and by (S2) it was run on every code of $\cL_{24}$ and reported none.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:aut}]
By~\cite[Theorem~6.3]{Bor15} the automorphism group is trivial or isomorphic to $C_2$, $C_3$, $C_2\times C_2$ or
$C_5$, and Theorem~\ref{thm:main} excludes $C_3$.
\end{proof}

Assumption~(S) was tested but not proved: (S1) by the tests of Section~\ref{sec:searchtests}, and (S2) by the checks
of Section~\ref{sec:runchecks}. An independent repetition of the whole search, by a program that is written
independently, is desirable.
Theorem~\ref{thm:main} leaves
the trivial group, $C_2$, $C_2\times C_2$ and $C_5$, and it says nothing about the existence of a binary doubly-even
self-dual $[72,36,16]$ code.

\subsection*{Acknowledgements}
We thank Oisin Robinson of the Irish Centre for High-End Computing for help, and we thank ICHEC for computing hours and access to Meluxina
under a Class C award.
The results reported in this paper
were obtained with the assistance of Claude and Claude Code.


\end{document}